\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}

\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Operators with a prescribed space of invariant subspaces},pdfauthor={Tejasvi Singh Tomar}}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\HH}{\mathcal{H}}
\newcommand{\cT}{\mathcal{T}}
\newcommand{\cA}{\mathcal{A}}
\DeclareMathOperator{\Lat}{Lat}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Prob}{Prob}
\DeclareMathOperator{\anc}{anc}
\DeclareMathOperator{\Anc}{Anc}
\newcommand{\ip}[2]{\langle #1, #2\rangle}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{question}[theorem]{Question}
\numberwithin{equation}{section}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title{Operators with a prescribed space of invariant subspaces}
\author{Tejasvi Singh Tomar}
\date{}

\begin{document}

\begin{abstract}
For a bounded operator $T$ on $\ell^2$ let $\Lat T$ be the set of its closed invariant subspaces with the strong operator topology of the corresponding orthogonal projections. This is a Polish space, that is, a separable completely metrizable space, and it has at least two points. We show that, conversely, every Polish space with at least two points is homeomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. The points corresponding to $0$ and to $\ell^2$ can be prescribed, any two distinct nontrivial invariant subspaces have intersection $0$ and a dense sum, and the spectrum of $T$ can be any nonempty compact connected subset of the plane. In particular, every Polish space is homeomorphic to the set of the nontrivial closed invariant subspaces of an operator on $\ell^2$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

Let $T$ be a bounded operator on a separable complex Hilbert space $\HH\ne0$, and let $\Lat T$ be the set of its closed invariant subspaces. We identify a closed subspace with the orthogonal projection onto it, so that $\Lat T$ carries the strong operator topology. A topological space is called \emph{Polish} if it is separable and completely metrizable. The set of all operators on $\HH$ of norm at most $1$ is a Polish space for the strong operator topology, the orthogonal projections form a closed subset of it, and an orthogonal projection $P$ belongs to $\Lat T$ if and only if $TP=PTP$. Hence $\Lat T$ is a Polish space, and it contains the two points $0$ and $\HH$. We show that there are no other restrictions.

\begin{theorem}\label{thm:main}
Let $Z$ be a Polish space, let $o$ and $\omega$ be two distinct points of $Z$, and let $\Sigma\subset\C$ be nonempty, compact and connected. There are a bounded operator $T$ on $\ell^2$ with $\sigma(T)=\Sigma$ and a homeomorphism $a\mapsto\HH_a$ of $Z$ onto $\Lat T$ such that $\HH_o=0$, $\HH_\omega=\ell^2$ and
\[
\HH_a\cap\HH_b=0,\qquad\overline{\HH_a+\HH_b}=\ell^2\qquad\text{for all }a\ne b\text{ in }Z\setminus\{o,\omega\}.
\]
For $a\in Z\setminus\{o,\omega\}$ the space $\HH_a$ has infinite dimension and infinite codimension.
\end{theorem}

\begin{corollary}\label{cor:Y}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item A topological space is homeomorphic to $\Lat T$ for an operator $T$ on $\ell^2$ if and only if it is a Polish space with at least two points.
\item For every Polish space $Y$, empty or not, there is an operator $T$ on $\ell^2$ such that the set of the nontrivial closed invariant subspaces of $T$ is homeomorphic to $Y$.
\end{enumerate}
\end{corollary}

\begin{proof}
(a) follows from the theorem and from the remarks at the beginning of this section. For~(b) apply the theorem to the topological sum of $Y$ and two points $o$ and $\omega$.
\end{proof}

For a scalar operator on $\C^2$ the space $\Lat T$ consists of two isolated points and a sphere, and for the Volterra operator it is homeomorphic to $[0,1]$. For the multiplication by the independent variable on $L^2(0,1)$ the elements of $\Lat T$ correspond to the measurable functions $(0,1)\to\{0,1\}$, with the topology of convergence in measure, and by a theorem of Bessaga and Pe\l czy\'nski \cite{BP72} the space of these functions is homeomorphic to $\ell^2$. An operator on $\ell^2$ without nontrivial closed invariant subspaces, that is, with $\Lat T=\{0,\ell^2\}$, was recently constructed in \cite{A5}. By Theorem~\ref{thm:main} and Corollary~\ref{cor:Y} the nontrivial closed invariant subspaces of an operator on $\ell^2$ can also form a circle, a Hilbert cube, a countably infinite discrete space, a space homeomorphic to the set of irrational numbers or again a space homeomorphic to $\ell^2$, and any two distinct subspaces among these have intersection $0$ and a dense sum. For $\Sigma=\{0\}$ the operator $T$ in Theorem~\ref{thm:main} is quasinilpotent. If $a\in Z\setminus\{o,\omega\}$, then the restriction of $T$ to $\HH_a$ and the compression of $T$ to $\HH_a^\perp$ have no nontrivial closed invariant subspaces.

Theorem~\ref{thm:main} prescribes only the topology of $\Lat T$. The order is the smallest possible one: $\HH_a\subsetneq\HH_b$ only if $a=o$ or $b=\omega$. In \cite[Question~12.2]{Tom26c} we asked whether every compact metrizable space with a closed partial order that is a lattice with at least two elements is order isomorphic and homeomorphic to $\Lat T$ for an operator $T$ on $\ell^2$. Theorem~\ref{thm:main}, with $o=0$ and $\omega=1$, gives a positive answer for the lattices in which any two distinct elements $a,b\ne0,1$ satisfy $a\wedge b=0$ and $a\vee b=1$.

The norm topology on the set of invariant subspaces was studied by Douglas and Pearcy \cite{DP68}. For this topology $\Lat T$ need not be separable; an example is the multiplication by the independent variable on $L^2(0,1)$.

\subsection*{Relation to earlier work}
Some cases of Theorem~\ref{thm:main} were known. If $Z=\{o,\omega\}$, it says that there is an operator with spectrum $\Sigma$ and without nontrivial closed invariant subspaces; see \cite{A5} and, for prescribed spectra, \cite{CoolRmal,NK26}. For finite $Z$ it is contained in \cite[Theorem~A]{Tom26c}, and for finite $Z$ and $\Sigma=\{0\}$ already in the theorem of Liu and Guo \cite{LG26}. Operators with a prescribed infinite space of invariant subspaces were first constructed by Yuan and Ren \cite{YR26}, for compact zero-dimensional spaces. More generally, they realize the inverse limits of finite lattices whose connecting maps are order-preserving surjections that preserve $0$ and $1$ \cite[Theorem~4]{YR26}. This contains Theorem~\ref{thm:main} for compact zero-dimensional $Z$ and $\Sigma=\{0\}$: if $o$ is the least element, $\omega$ is the greatest element and all other elements are incomparable, then $Z$ is a limit of this kind, because every map between finite lattices with this order that preserves $0$ and $1$ is order-preserving. For compact zero-dimensional $Y$ with at least three points they show moreover that the operator $T$ in Corollary~\ref{cor:Y}(b) can be chosen such that the weakly closed algebra generated by $T$ is an abelian Kadison--Singer algebra \cite[Theorem~8]{YR26}.

The construction of Yuan and Ren modifies that of \cite{A5}. Ours follows Liu and Guo \cite{LG26}, who developed the method of \cite{A5} further, in the version of \cite{Tom26c}, which also contains the construction for a prescribed spectrum, following \cite{NK26}. The results of \cite{Tom26c} that we use are quoted with their numbers; everything that is changed is proved here.

It is known that every nonempty Polish space is homeomorphic to the set of the extreme points of a metrizable Choquet simplex, see Haydon \cite{Hay75}. We do not use this fact, but Proposition~\ref{prop:scheme} is a version of it that is adapted to our construction, and the data in this proposition correspond to the representing matrices of simplices in \cite{LL71}.

\subsection*{The idea of the proof}
The operator $T$ is a limit of operators $S_s$ on finite-dimensional spaces $E_s$. The space $E_s$ is the direct sum of finitely many subspaces, called blocks, which are invariant under $S_s$ and are far from being orthogonal. The next space $E_{s+1}$ contains many copies of $E_s$, and $x\in E_s$ is identified with $2^{-1/2}(x,0,\dots,0,x)$, so it is distributed over the first and the last copy. With the method of \cite{LG26,Tom26c} one can introduce a new block such that the first components of its elements lie in a block $A_i$ and the last components in a sum $A_i+A_j$; here the space for the first components is always contained in the space for the last components. The new observation is that in each block the roles of the first and of the last copy can be exchanged, independently of the other blocks. So we can introduce a new block $A_w$ whose elements have their first components in $A_i$ and their last components in $A_j$, for arbitrary $i$ and $j$, and which almost contains all vectors $(g,0,\dots,0,g')$ with $g\in A_i$ and $g'\in A_j$. The compression to $E_s$ of the orthogonal projection onto $A_w$ is then approximately the mean of the projections onto $A_i$ and $A_j$. By repeating this step we obtain new blocks for which this compression is approximately any given convex combination of the projections onto the old blocks.

Apart from auxiliary blocks, the blocks are indexed by points of $Z$, and by graph steps as in \cite{LG26} the sum of any two of them comes close to the whole space. We embed $Z$ into a compact metrizable space $X$. With every $y\in X$ we associate, after each round $n$ of the construction, a convex combination of the projections onto the blocks; these converge to an operator $\Phi(y)$ with $0\le\Phi(y)\le1$ as $n\to\infty$. For $a\in Z$ the weights are redistributed completely in infinitely many rounds, to new points near $a$. The projections onto different new blocks are almost independent of each other, so each time the variance of the convex combination decreases by a certain factor. We arrange that the product of these factors is $0$. Then $\Phi(a)$ is a projection, the projection onto $\HH_a$. For $y\in X\setminus Z$ we arrange that $\Phi(y)$ is a nontrivial convex combination of finitely many of the projections onto the spaces $\HH_a$. Then $\Phi(y)v=v$ and $\Phi(y)w=0$ imply $v=0$ or $w=0$, and therefore such limits do not produce new invariant subspaces.

Section~\ref{sec:schemes} contains the topological part of the proof. The finite-dimensional models and the four kinds of steps are described in Sections~\ref{sec:models} and~\ref{sec:steps}, and the operator $T$ is constructed in Section~\ref{sec:operator}. In Section~\ref{sec:spaces} we study the operators $\Phi(y)$ and the spaces $\HH_a$. In Section~\ref{sec:excl} we show that there are no other invariant subspaces and finish the proof.

\subsection*{Conventions}
Operators are bounded and linear, Hilbert spaces are complex, and inner products are linear in the first variable. We write $\mathcal B(E)$ for the algebra of all operators on a Hilbert space $E$ and $P_M$ for the orthogonal projection onto a closed subspace $M$; the symbol $1$ also denotes identity operators. For a Hilbert space $F$ and $D\ge1$ let $F^D$ be the orthogonal sum of $D$ copies of $F$; its elements are written $\xi=(\xi_0,\dots,\xi_{D-1})$, and $G^{\oplus D}=G\oplus\dots\oplus G$ for an operator $G$ on $F$. We write $\dot\sum$ for a direct sum of subspaces, whose summands need not be orthogonal. For a polynomial $q(z)=\sum_jc_jz^j$ let $|q|_1=\sum_jj|c_j|$; then
\begin{equation}\label{eq:price}
\|q(S)-q(S')\|\le|q|_1\|S-S'\|\qquad(\|S\|,\|S'\|\le1).
\end{equation}
For a finite set $V$ let $\Prob(V)$ be the set of the probability measures on $V$, let $\delta_v$ be the Dirac measure at $v\in V$, and let $\supp\nu=\{v\in V:\nu(v)>0\}$. For real measures on $V$ let $\|\nu\|_1=\sum_{v\in V}|\nu(v)|$. If $V\subseteq V'$, we regard $\Prob(V)$ as a subset of $\Prob(V')$.

\section{Schemes}\label{sec:schemes}

This section contains the topological part of the proof. Let $Z$ be a Polish space, and let $o\ne\omega$ be points of $Z$. We use two standard facts, see \cite{Kec95}: every separable metrizable space is homeomorphic to a subspace of a compact metrizable space, and every completely metrizable subspace of a metrizable space is a $G_\delta$ set. So we can fix a compact metrizable space $X$ that contains $Z$ as a dense subspace, and a metric $d\le1$ on $X$ that defines the topology, and $X\setminus Z$ is a countable union of compact sets. For $y\in X$ and a compact set $C\subseteq X$ let $d(y,C)$ be the distance, with $d(y,\emptyset)=1$. We use the same notation for a continuous pseudometric $\varrho:X\times X\to[0,\infty)$.

\subsection{An exhaustion of the complement}

\begin{lemma}\label{lem:exh}
There are compact sets $F_1\subseteq F_2\subseteq\cdots$ with $\bigcup_pF_p=X\setminus Z$ such that for every $a\in Z$ there are infinitely many $p$ with $d(a,F_p)\ge2^{-p-2}$.
\end{lemma}

\begin{proof}
Let $X\setminus Z=\bigcup_mC_m$ with compact sets $\emptyset=C_0\subseteq C_1\subseteq C_2\subseteq\cdots$, and let
\[
F_p=\bigcup_{0\le m<p}\{y\in C_{m+1}:d(y,C_m)\ge2^{-p}\}.
\]
The sets $F_p$ are compact and increase with $p$. Their union is $X\setminus Z$, because $d(y,C_m)>0$ for $y\in C_{m+1}\setminus C_m$.

Let $a\in Z$ and $\rho_m=d(a,C_m)$; so $1=\rho_0\ge\rho_1\ge\cdots>0$. If $y\in C_{m+1}$ and $d(y,C_m)\ge2^{-p}$, then $d(a,y)\ge\rho_{m+1}$, and in the case $\rho_m\le2^{-p-1}$ also $d(a,y)\ge2^{-p}-\rho_m\ge2^{-p-1}$. So $d(a,F_p)\ge2^{-p-2}$ holds if
\begin{equation}\label{eq:rho}
\rho_{m+1}\ge2^{-p-2}\quad\text{for all }m\text{ with }\rho_m>2^{-p-1}.
\end{equation}
If $\inf_m\rho_m>0$, this is true for all large $p$. Otherwise, for every $k$ with $\rho_k<1/4$ let $p\ge1$ be the integer with $2^{-p-2}\le\rho_k<2^{-p-1}$. If $\rho_m>2^{-p-1}$, then $m<k$ and $\rho_{m+1}\ge\rho_k\ge2^{-p-2}$. So~\eqref{eq:rho} holds for this $p$, and $p\to\infty$ as $k\to\infty$.
\end{proof}

\subsection{The statement}
Let $V_0\subseteq V_1\subseteq\cdots$ be finite subsets of $Z$, and for $n\ge0$ and $z\in V_{n+1}$ let $b_{n,z}\in\Prob(V_n)$, with $b_{n,z}=\delta_z$ for $z\in V_n$. For $n\ge0$ and $v\in\bigcup_NV_N$ we define the set $\anc_n(v)\subseteq V_n$ of the \emph{ancestors} of $v$ in $V_n$ by
\[
\anc_n(v)=\{v\}\ \ (v\in V_n),\qquad\anc_n(v)=\bigcup_{u\in\supp b_{N,v}}\anc_n(u)\ \ (v\in V_{N+1}\setminus V_N,\ N\ge n).
\]
Let $\eta_n=2^{-n-3}/|V_n|$.

\begin{proposition}\label{prop:scheme}
There are finite sets $\{o,\omega\}=V_0\subseteq V_1\subseteq\cdots\subseteq Z$, continuous maps $\nu_n:X\to\Prob(V_n)$, $n\ge0$, and for $n\ge0$ and $z\in V_{n+1}$ continuous functions $t_{n,z}:X\to[0,1]$ and measures $b_{n,z}\in\Prob(V_n)$ whose values are dyadic rational numbers, with the following properties, where $\sum_z$ is the sum over $z\in V_{n+1}$.
\begin{enumerate}[label=(S\arabic*)]
\item\label{s1} $\nu_n(v)=\delta_v$ for $v\in V_n$, $\ \sum_zt_{n,z}\le1$, and $\nu_{n+1}=\bigl(1-\sum_zt_{n,z}\bigr)\nu_n+\sum_zt_{n,z}\delta_z$.
\item\label{s2} $b_{n,z}=\delta_z$ for $z\in V_n$. If $z\in V_{n+1}$, $y\in X$ and $t_{n,z}(y)>0$, then $\|b_{n,z}-\nu_n(y)\|_1\le\eta_n$.
\item\label{s3} For every $y\in X\setminus Z$ there is $m$ such that $\nu_n(y)=\nu_m(y)$ for all $n\ge m$, and $\nu_m(y)$ is not a Dirac measure.
\item\label{s4} For $a\in Z$ let $\Anc_n(a)=\bigcup_{N\ge n}\bigcup_{v\in\supp\nu_N(a)}\anc_n(v)$. If $a\ne b$ in $Z$, then $\Anc_n(a)\cap\Anc_n(b)=\emptyset$ for all sufficiently large $n$.
\item\label{s5} For $a\in Z$ let $\mathsf N(a)$ be the set of all $n$ with $\sum_zt_{n,z}(a)=1$. Then
\[
\sum_{n\in\mathsf N(a)}\ \sum_zt_{n,z}(a)^2=\infty .
\]
\end{enumerate}
\end{proposition}

One may think of $V_n$ as the set of the points that have been introduced up to the time $n$, of $\nu_n(y)$ as the position of $y$ relative to these points, and of $b_{n,z}$ as the position at which a new point $z$ is introduced. The properties are used as follows. By~\ref{s1} and~\ref{s2} the positions of $y$ at the times $n$ and $n+1$ are compatible up to the error $\eta_n$; this gives the limit $\Phi(y)$ (Lemma~\ref{lem:Phi}). By~\ref{s3} $\Phi(y)$ is a nontrivial convex combination of projections if $y\notin Z$. By~\ref{s5} the mass of $\nu_n(a)$, $a\in Z$, is redistributed completely in infinitely many rounds, with weights whose squares have an infinite sum; this implies that $\Phi(a)$ is a projection (Lemma~\ref{lem:proj}). Finally,~\ref{s4} separates the spaces $\HH_a$ and $\HH_b$ (Proposition~\ref{prop:Ha}).

By~\ref{s1} we have $\nu_N(v)=\delta_v$ for $v\in V_n$ and $N\ge n$, so $\Anc_n(v)=\{v\}$. Moreover $\supp\nu_n(a)\subseteq\Anc_n(a)$.

\subsection{One round}\label{ss:round}
The passage from $V_n$ and $\nu_n$ to $V_{n+1}$ and $\nu_{n+1}$ is called a round. There are two kinds of rounds, which treat the points of a given compact set $C$. In a \emph{touch round} every $y\in C$ receives a positive weight at a nearby point of $Z$, but no point outside $Z$ receives the full weight at a single point; we use this to achieve that $\nu_{n+1}(y)$ is not a Dirac measure for given points $y\notin Z$. In a \emph{refresh round} the whole mass of $\nu_n(y)$, $y\in C$, is moved to points near $y$.

Let $V_n$ and a continuous $\nu_n:X\to\Prob(V_n)$ with $\nu_n(v)=\delta_v$ for $v\in V_n$ be given. Let $\varrho$ be a continuous pseudometric on $X$ such that $\nu_n(y)=\nu_n(y')$ whenever $\varrho(y,y')=0$; then $\varrho(v,v')>0$ for $v\ne v'$ in $V_n$. Let $C\subseteq X$ be compact, possibly empty, and let $r\in(0,1)$ be so small that $\varrho(v,v')>r$ for $v\ne v'$ in $V_n$ and that
\begin{equation}\label{eq:osc}
\|\nu_n(y)-\nu_n(y')\|_1\le\eta_n/2\qquad\text{if }y,y'\in X,\ \varrho(y,y')<2r .
\end{equation}
All sufficiently small $r$ have these properties, because $X$ is compact. We consider the finite sets $V$ with
\[
V_n\subseteq V\subseteq V_n\cup\{z\in Z:\varrho(z,C)<r\}
\]
whose elements have pairwise $\varrho$-distances greater than $r$. The number of their elements is bounded, since $X$ is compact; let $V_{n+1}$ be such a set with the largest number of elements. Then
\begin{equation}\label{eq:net}
\text{for every }y\in C\text{ there is }z\in V_{n+1}\text{ with }\varrho(y,z)\le r .
\end{equation}
Indeed, there are $z_k\in Z$ with $z_k\to y$ and $\varrho(z_k,C)<r$. By the choice of $V_{n+1}$ every $z_k$ has $\varrho$-distance at most $r$ from an element of $V_{n+1}$, and one of these elements occurs for infinitely many $k$.

Choose $r^+$ with $r<r^+\le2r$ and $r^+\le\varrho(z,z')$ for all $z\ne z'$ in $V_{n+1}$. Put
\[
\theta_z(y)=\max\bigl(0,1-\varrho(y,z)/r^+\bigr),\qquad t_{n,z}=\frac{\theta_z}{\max\bigl(c,\sum_{z'\in V_{n+1}}\theta_{z'}\bigr)}\qquad(z\in V_{n+1}),
\]
with $c=1$ in a touch round and $c=1-r/r^+$ in a refresh round, and define $\nu_{n+1}$ by~\ref{s1}. For $z\in V_{n+1}\setminus V_n$ let $b_{n,z}$ be a measure with dyadic rational values such that $\supp b_{n,z}\subseteq\supp\nu_n(z)$ and $\|b_{n,z}-\nu_n(z)\|_1\le\eta_n/2$. For $z\in V_n$ let $b_{n,z}=\delta_z$.

These objects have the following properties.
\begin{enumerate}[label=(R\arabic*)]
\item\label{r1} The functions $t_{n,z}$ are continuous, and their sum is at most $1$. Since $\theta_{z'}(z)=0$ for $z\ne z'$ in $V_{n+1}$, we have $t_{n,z}(z)=1$ and $\nu_{n+1}(z)=\delta_z$ for $z\in V_{n+1}$. So~\ref{s1} holds. If $\varrho(y,y')=0$, then $\nu_{n+1}(y)=\nu_{n+1}(y')$.
\item\label{r2} If $t_{n,z}(y)>0$, then $\varrho(y,z)<2r$; so~\ref{s2} follows from~\eqref{eq:osc}. If $\varrho(y,C\cup V_n)\ge3r$, then $t_{n,z}(y)=0$ for all $z\in V_{n+1}$, and $\nu_{n+1}(y)=\nu_n(y)$.
\item\label{r3} In a refresh round $\sum_zt_{n,z}(y)=1$ for all $y\in C$, because of~\eqref{eq:net}.
\item\label{r4} In a touch round $t_{n,z}(y)<1$ if $\varrho(y,z)>0$.
\end{enumerate}

\subsection{The construction}
Let $F_p$ be as in Lemma~\ref{lem:exh}, $F_0=\emptyset$, and let $K_p=\{y\in X:d(y,F_p)\ge2^{-p-3}\}$. The compact sets $K_p$ and $F_p$ are disjoint. We start with $V_0=\{o,\omega\}$ and $\nu_0=(1-f)\delta_o+f\delta_\omega$, where $f(y)=d(y,o)/(d(y,o)+d(y,\omega))$. The construction consists of phases $p=1,2,\dots$, and phase $p$ consists of one touch round followed by $N_p$ refresh rounds. The touch round treats the points of $F_p$; after it $\nu_n$ is not changed on $F_p$ any more. The refresh rounds treat the points of $K_p$, which stay away from $F_p$. By Lemma~\ref{lem:exh} every $a\in Z$ belongs to $K_p$ for infinitely many $p$; this is the reason for the special choice of the sets $F_p$.

Let $n_p$ be the number $n$ at the beginning of phase $p$; so $n_1=0$ and $n_{p+1}=n_p+1+N_p$. The number $r$ in the round that leads from $V_n$ to $V_{n+1}$ is denoted by $r_n$. We shall see by induction on $p$ that
\begin{equation}\label{eq:nondirac}
\nu_{n_p}(y)\text{ is not a Dirac measure for any }y\in F_{p-1}.
\end{equation}
For $p=1$ this condition is void. We also construct continuous pseudometrics $\varrho_p$ and numbers $\alpha_p>0$, and put $\varrho_0=d$ and $\alpha_0=2$.

\emph{Step 1: the number $h_p$.} Choose $h_p\in(0,2^{-p-4}]$ such that $d(y,y')<2h_p$ implies $\varrho_{p-1}(y,y')<\alpha_{p-1}/2$.

\emph{Step 2: the touch round.} Let $n=n_p$. We take $\varrho=d$ and $C=F_p^\delta$, where $F_p^\delta$ is the set of all $y\in F_p$ for which $\nu_n(y)$ is a Dirac measure. This set is compact, and it is disjoint from $F_{p-1}$ by~\eqref{eq:nondirac}; and $V_n\subset Z$ is disjoint from $F_p$. Let $r_n$ be so small that also
\[
2r_n\le h_p,\qquad3r_n\le d(y,y')\ \ (y\in F_{p-1},\ y'\in F_p^\delta\cup V_n),\qquad r_n<d(y,v)\ \ (y\in F_p^\delta,\ v\in V_n).
\]
By~\ref{r2} $\nu_{n+1}=\nu_n$ on $F_{p-1}$. We claim that $\nu_{n+1}(y)$ is not a Dirac measure for $y\in F_p$. Since $y\notin Z$, all numbers $t_{n,z}(y)$ are less than $1$ by~\ref{r4}. If their sum is $1$, at least two of them are positive, and the claim is clear. Let their sum be less than $1$. Then $\supp\nu_n(y)\subseteq\supp\nu_{n+1}(y)$, and we may assume that $\nu_n(y)=\delta_v$ with $v\in V_n$. So $y\in F_p^\delta$, and by~\eqref{eq:net} there is $z\in V_{n+1}$ with $d(y,z)\le r_n$. Then $t_{n,z}(y)>0$ and $z\ne v$, so $\supp\nu_{n+1}(y)$ contains $v$ and $z$.

\emph{Step 3: a pseudometric.} Let $n=n_p+1$, and let $f_1,f_2,\ldots:X\to[0,1]$ be continuous functions that separate the points of $X$. For $l\ge1$ let $k=l+|V_n|$,
\[
g=(f_1,\dots,f_l,\nu_n):X\to\R^l\times\R^{V_n}=\R^k,\qquad\varrho_p(y,y')=|g(y)-g(y')|
\]
with the Euclidean norm. The compact sets of all $(y,y')$ with $f_i(y)=f_i(y')$ for $i\le l$ decrease to the diagonal of $X\times X$ as $l\to\infty$. So for large $l$ they do not meet the compact sets $F_p\times(K_p\cup V_n)$ and $\{(y,y'):d(y,y')\ge h_p\}$. We fix such an $l$. Then $\varrho_p(y,y')>0$ for $y\in F_p$ and $y'\in K_p\cup V_n$, and there is $\alpha_p>0$ with
\begin{equation}\label{eq:alpha}
\varrho_p(y,y')<\alpha_p\ \Longrightarrow\ d(y,y')<h_p .
\end{equation}
Let $N_p=5^k$. The number $N_p$ must be known before the radii $r_n$ are chosen. This is the reason for the pseudometric $\varrho_p$: for every $r>0$, a ball of radius $2r$ in $\R^k$ contains at most $5^k$ points with pairwise distances greater than $r$, whereas for the metric $d$ there is in general no bound that is independent of $r$.

\emph{Step 4: the refresh rounds.} For $n_p<n<n_{p+1}$ we make refresh rounds with $\varrho=\varrho_p$ and $C=K_p$. For the first of these rounds $\varrho_p(y,y')=0$ implies $\nu_n(y)=\nu_n(y')$ by the definition of $g$, and by~\ref{r1} this remains true for the later rounds. The numbers $r_n$ are chosen such that also
\[
\sum_{n_p<n<n_{p+1}}2r_n\le\alpha_p/2,\qquad3r_n\le\varrho_p(y,y')\ \ (y\in F_p,\ y'\in K_p\cup V_n).
\]
This is possible: the elements $z$ of $V_{n+1}\setminus V_n$ satisfy $\varrho_p(z,K_p)<r_n$, so $\varrho_p(y,z)\ge3r_n-r_n>0$ for $y\in F_p$, and the condition for the next round can again be satisfied. By~\ref{r2} the refresh rounds do not change $\nu_n$ on $F_p$. So~\eqref{eq:nondirac} holds for $p+1$.

\subsection{Proof of Proposition~\ref{prop:scheme}}
Properties~\ref{s1} and~\ref{s2} have been shown. Let $y\in X\setminus Z$, say $y\in F_p$. After the touch round of phase $p$ the measure $\nu_n(y)$ is not a Dirac measure. By Step~4 of phase $p$ and by Steps~2 and~4 of the later phases it is not changed any more. This is~\ref{s3}.

Let $a\in Z$, and let $p$ be such that $d(a,F_p)\ge2^{-p-2}$. For $n_p<n<n_{p+1}$ we have $a\in K_p$ and $\sum_zt_{n,z}(a)=1$ by~\ref{r3}. If $t_{n,z}(a)>0$, then $|g(z)-g(a)|<2r_n$, where $g:X\to\R^k$ is the map of Step~3, and the points $g(z)$, $z\in V_{n+1}$, have pairwise distances greater than $r_n$. The balls of radius $r_n/2$ about the points $g(z)$ with $t_{n,z}(a)>0$ are disjoint and are contained in the ball of radius $5r_n/2$ about $g(a)$. So there are at most $5^k=N_p$ such points, and $\sum_zt_{n,z}(a)^2\ge1/N_p$ by the Cauchy--Schwarz inequality. The sum over the $N_p$ refresh rounds of phase $p$ is at least $1$. By Lemma~\ref{lem:exh} there are infinitely many such $p$, and this gives~\ref{s5}.

For~\ref{s4} let again $a\in Z$ and $d(a,F_p)\ge2^{-p-2}$. We show that
\begin{equation}\label{eq:shrink}
\Anc_n(a)\subseteq\mathsf B:=\{u\in X:d(a,u)<2^{-p-3}\}\qquad\text{for all }n\ge n_p+2 .
\end{equation}
If $a\ne b$ in $Z$, we can apply this with some $p$ to $a$ and with some $p'$ to $b$, where $2^{-p-3},2^{-p'-3}\le d(a,b)/2$, and~\ref{s4} follows.

For $q\ge p$ and $n_q<N\le n_{q+1}$ let
\[
U_N=\Bigl\{y\in X:\varrho_q(a,y)<\alpha_q-\sum_{n_q<i<N}2r_i\Bigr\}.
\]
Then $U_N\supseteq\{y:\varrho_q(a,y)<\alpha_q/2\}$. For all $N>n_p$ we have $U_{N+1}\subseteq U_N$ and
\begin{equation}\label{eq:drift}
y\in U_{N+1},\ v\in V_{N+1},\ t_{N,v}(y)>0\ \Longrightarrow\ v\in U_N .
\end{equation}
If $n_q<N<n_{q+1}$, this is clear, since $\varrho_q(y,v)<2r_N$ by~\ref{r2}. Let $N=n_{q+1}$ and $y\in U_{N+1}$, that is, $\varrho_{q+1}(a,y)<\alpha_{q+1}$. Then $d(a,y)<h_{q+1}$ by~\eqref{eq:alpha}, and $d(y,v)<2r_N\le h_{q+1}$ if $t_{N,v}(y)>0$. By Step~1 of phase $q+1$ we get $\varrho_q(a,y)<\alpha_q/2$ and $\varrho_q(a,v)<\alpha_q/2$, so $y,v\in U_N$. Note also that $U_N\subseteq U_{n_p+1}\subseteq\{y:d(a,y)<h_p\}\subseteq\mathsf B$ by~\eqref{eq:alpha} and since $h_p\le2^{-p-4}$.

We show by induction on $N$ that
\begin{equation}\label{eq:ancB}
\anc_n(v)\subseteq\mathsf B\qquad\text{for }n_p+2\le n\le N,\ y\in U_N,\ v\in\supp\nu_N(y).
\end{equation}
For $y=a$ this gives~\eqref{eq:shrink}. Let $N\ge n_p+2$, suppose that~\eqref{eq:ancB} holds for all smaller values of $N$, and let $n$, $y$ and $v$ be as in~\eqref{eq:ancB}. Since $y\in U_N$, we have $d(a,y)<h_p\le2^{-p-4}$, so $d(y,F_p)\ge2^{-p-3}$, that is, $y\in K_p$. By~\ref{r3} all weights of $\nu_{n_p+2}(y)$ were given in the round that leads from $n_p+1$ to $n_p+2$. So there is $M$ with $n_p+1\le M<N$ and $t_{M,v}(y)>0$. Since $y\in U_N\subseteq U_{M+1}$, \eqref{eq:drift} gives $v\in U_M\subseteq\mathsf B$. If $n>M$, then $v\in V_{M+1}\subseteq V_n$ and $\anc_n(v)=\{v\}\subseteq\mathsf B$. Let $n\le M$. Then $\anc_n(v)$ is contained in the union of the sets $\anc_n(u)$, $u\in\supp\nu_M(v)$: this is trivial if $v\in V_M$, and otherwise it follows from $\supp b_{M,v}\subseteq\supp\nu_M(v)$. By the induction hypothesis for $M$ and the point $v\in U_M$ this union is contained in $\mathsf B$.\qed

\section{Models}\label{sec:models}

In this section we adapt the models and the lifting proposition of \cite{Tom26c}; some letters are different from those used there. For $\alpha\ne0$ the operator $\alpha T+\beta$ has the same invariant subspaces as $T$. So if Theorem~\ref{thm:main} holds for $\Sigma$, then it holds for $\alpha\Sigma+\beta$. As in \cite[Section~3.1]{Tom26c} we may therefore assume that
\begin{equation}\label{eq:norm}
0\in\Sigma\subseteq\{|z|\le1/8\}\quad\text{and}\quad|z-z_0|\le|z_0|\text{ for all }z\in\Sigma,\ \text{with some }z_0\ne0 .
\end{equation}
From now on~\eqref{eq:norm} is assumed. We use two lemmas of \cite{Tom26c}, which are proved there.

\begin{lemma}[{\cite[Lemma~3.1]{Tom26c}}]\label{lem:small}
Let $\mathcal P$ be a bounded subset of a finite-dimensional space of polynomials $p$ with $p(0)=0$, let $n\ge1$ and $\varepsilon>0$. There is a constant $c$ such that for every $p\in\mathcal P$ there is a polynomial $\tilde p$ with $\tilde p\equiv p$ modulo $z^n$, $\sup_\Sigma|\tilde p|\le\varepsilon$ and $|\tilde p|_1\le c$.
\end{lemma}

A nilpotent operator $A$ on a $d$-dimensional space, $d\ge1$, is cyclic if and only if $A^{d-1}\ne0$, that is, if it is similar to a single Jordan block. Every nilpotent operator on a finite-dimensional Hilbert space is a limit of cyclic nilpotent operators.

\begin{lemma}[{\cite[Lemma~3.3]{Tom26c}}]\label{lem:chain}
Let $A$ be a cyclic nilpotent operator on a Hilbert space $F$ of dimension $d$, let $\tau>0$, $\|A\|+\tau<1$, and let $u,v\in\C$ with $|u|,|v|\le1$. For all sufficiently large $D$ there is an operator $\mathsf Y$ on $F^D$ such that for all sufficiently small $\varsigma>0$ there is a cyclic nilpotent operator $W$ on $F^D$ with
\[
W^d=\varsigma\mathsf Y,\quad\|W-A^{\oplus D}\|<\tau,\quad\|\mathsf Y\|\le\|A\|+\tau,\quad\|\mathsf Y-\diag(uA,0,\dots,0,vA)\|\le2\tau .
\]
Moreover, the following holds.
\begin{enumerate}[label=(\roman*)]
\item If $k\ge0$, $dD\ge2d^2+k$, $\xi\in F^D$ and $\xi_0\ne0$, then every vector $(0,\dots,0,x)$, $x\in F$, is of the form $q(W)\xi$ with $q\in z^k\C[z]$.
\item $(0,\dots,0,x)\in\ker W^{d^2}$ for all $x\in F$.
\item If $D\ge2d$, then $\xi_0=0$ for all $\xi\in\ker W^{d^2}$.
\end{enumerate}
\end{lemma}

Let $I$ be a nonempty finite set. A \emph{model over $I$} consists of a finite-dimensional Hilbert space $E$, a decomposition $E=\dot\sum_{i\in I}A_i$ into a direct sum of subspaces of the same dimension $d>4|I|+2$, which need not be orthogonal, and an operator $S$ on $E$ with $\|S\|<1$ and $SA_i\subseteq A_i$ such that every $T_i=S|_{A_i}$ is nilpotent and cyclic. We call $A_i$ the \emph{block} with the index $i$. For $J\subseteq I$ let $E[J]=\sum_{i\in J}A_i$. For $x\in E$ let $x^{(i)}\in A_i$ be the components of $x$, and let $\kappa$ be the sum over $i\in I$ of the norms of the projections $x\mapsto x^{(i)}$; so $\kappa\ge|I|$. Finally let
\[
\mathcal W(E)=\{U\in\mathcal B(E):\|U\|\le1,\text{ and for each }i\in I\text{ there is }q_i\in z^{2|I|}\C[z]\text{ with }U|_{A_i}=q_i(T_i)\}.
\]

The bound on $d$ and the exponent $2|I|$ are needed only in the proof of Proposition~\ref{prop:lift}(c).

Let $D\ge2$ and let $R$ be a finite-dimensional Hilbert space, possibly $0$, and let $0_R$ be the zero operator on $R$. We write the elements of $E'=E^D\oplus R$ as $x=(x_0,\dots,x_{D-1};x_R)$ and put
\begin{gather*}
\iota:E\to E',\quad \iota x=2^{-1/2}(x,0,\dots,0,x;0),\qquad\Delta(U,V)=\diag(U,0,\dots,0,V)\oplus0_R\in\mathcal B(E'),\\
\Lambda_\pm:E'\to E,\quad \Lambda_-x=\sqrt2\,x_0,\quad \Lambda_+x=\sqrt2\,x_{D-1}.
\end{gather*}
The map $\iota$ is an isometry with $\iota^*x=2^{-1/2}(x_0+x_{D-1})=\frac12(\Lambda_-x+\Lambda_+x)$, $\Lambda_\pm\iota=1$, and for $x,y\in E'$
\begin{gather}
\|\Lambda_-x\|^2+\|\Lambda_+x\|^2\le2\|x\|^2,\label{eq:energy}\\
\ip{\Delta(U,V)x}y=\tfrac12\bigl(\ip{U\Lambda_-x}{\Lambda_-y}+\ip{V\Lambda_+x}{\Lambda_+y}\bigr).\label{eq:average}
\end{gather}

The next proposition says that polynomials in the operator of the next model can act on the first and on the last copy of $E$ almost like two arbitrary elements of $\mathcal W(E)$, with coefficients that are bounded in advance and with small values on $\Sigma$. Moreover, the roles of the first and of the last copy can be prescribed for each block.

\begin{proposition}\label{prop:lift}
Let a model $(E;(A_i)_{i\in I};S)$, a set $I^-\subseteq I$ and $\gamma,\delta,\varepsilon>0$ be given. There are $D\ge2$, a model $(E^D;(A_i^D)_{i\in I};W)$ over $I$ with $\|W-S^{\oplus D}\|<\gamma$ and numbers $\theta>0$ and $c$ such that the following holds, where $W_i=W|_{A_i^D}$.
\begin{enumerate}[label=(\alph*)]
\item Let $i\in I\setminus I^-$. If $\xi\in A_i^D$ and $\xi_0\ne0$, then every vector $(0,\dots,0,g)$ with $g\in A_i$ is of the form $q(W_i)\xi$ with $q\in z^{2|I|}\C[z]$. There is a $W_i$-invariant subspace $L_i\subseteq A_i^D$ that contains all $(0,\dots,0,g)$, $g\in A_i$, such that $\xi_0=0$ for all $\xi\in L_i$.
\item Let $i\in I^-$. There is a $W_i$-invariant subspace $L_i\subseteq A_i^D$ that contains all $(g,0,\dots,0)$, $g\in A_i$, such that $\xi_{D-1}=0$ for all $\xi\in L_i$.
\item Let $I'\supseteq I$ be a finite set with $|I'|\le|I|+1$, $R$ a finite-dimensional Hilbert space, $M$ a normal operator on $R$ with $\sigma(M)\subseteq\Sigma$, and let $S'$ be the operator of a model over $I'$ on $E'=E^D\oplus R$ with $\|S'-W\oplus M\|<\theta$. Then for all $U,V\in\mathcal W(E)$ there is $q\in z^{2|I'|}\C[z]$ with
\begin{equation}\label{eq:lift}
|q|_1\le c,\quad\sup_\Sigma|q|\le\varepsilon,\quad q(S')\in\mathcal W(E'),\quad\|q(S')-\Delta(U,V)\|<\delta .
\end{equation}
\end{enumerate}
\end{proposition}

We call the blocks $A_i$ with $i\in I^-$ \emph{reversed}. For $I^-=\emptyset$ the proposition is \cite[Lemma~3.3 and Proposition~3.4]{Tom26c}. Without the condition on $\Sigma$ and for $I'=I$ this case is due to Liu and Guo \cite{LG26} and, for one block, to \cite{A5}. The proof for reversed blocks is the same, since one can choose the operators $W_i$ for each block separately.

\begin{proof}
Let $k=2|I|$. We choose $k$ pairwise distinct numbers $u_{i,-},u_{i,+}\in(0,1]$, $i\in I$. Let $\tau>0$ be small. We apply Lemma~\ref{lem:chain} to each $A=T_i$, with $u=u_{i,-}$ and $v=u_{i,+}$ if $i\notin I^-$, and with $u=u_{i,+}$ and $v=u_{i,-}$ if $i\in I^-$. For all sufficiently large $D$ and all sufficiently small $\varsigma>0$, which can be chosen independently of $i$, the lemma gives a cyclic nilpotent operator $W_i$ and an operator $\mathsf Y_i$ on $A_i^D$. We choose $D$ such that also $D\ge2d$ and $dD\ge2d^2+k$. If $i\in I^-$, we conjugate both operators with the unitary operator $(\xi_0,\dots,\xi_{D-1})\mapsto(\xi_{D-1},\dots,\xi_0)$ of $A_i^D$ and denote the results again by $W_i$ and $\mathsf Y_i$. This unitary operator commutes with $\mathsf X_i=T_i^{\oplus D}$, and by the conjugation the first and the last entry of a diagonal operator are exchanged. So for all $i\in I$ we have
\begin{equation}\label{eq:WY}
W_i^d=\varsigma\mathsf Y_i,\quad\|W_i-\mathsf X_i\|<\tau,\quad\|\mathsf Y_i\|\le\|T_i\|+\tau,\quad\|\mathsf Y_i-\mathsf Z_i\|\le2\tau,
\end{equation}
where $\mathsf Z_i=\diag(u_{i,-}T_i,0,\dots,0,u_{i,+}T_i)$. Let $W$ be the operator on $E^D$ that acts as $W_i$ on $A_i^D$. If an operator $G$ on $E^D$ leaves all $A_i^D$ invariant, then $\|G\|\le\kappa\max_i\|G|_{A_i^D}\|$. So $\|W-S^{\oplus D}\|\le\kappa\tau$. For small $\tau$ this is less than $\gamma$, all operators in~\eqref{eq:WY} are contractions, and $\|W\|<1$.

For $i\notin I^-$ the properties in~(a) are contained in Lemma~\ref{lem:chain}(i)--(iii), with $L_i=\ker W_i^{d^2}$. After the conjugation the same statements give~(b).

(c) We may assume that $\delta\le1$. For $U,V\in\mathcal W(E)$ we write
\[
U|_{A_i}=\sum_{l=k}^{d-1}t_{l,i,-}T_i^l,\qquad V|_{A_i}=\sum_{l=k}^{d-1}t_{l,i,+}T_i^l\qquad(i\in I),
\]
and for $k\le l<d$ let $a_{l,1},\dots,a_{l,k}$ be the solution of the linear system $\sum_{r=1}^k a_{l,r}u_{i,\pm}^r=t_{l,i,\pm}$, $i\in I$; the system has a unique solution, since the numbers $u_{i,\pm}$ are distinct and not $0$. Since $\mathcal W(E)$ is bounded and $T_i^k,\dots,T_i^{d-1}$ are linearly independent, all $|a_{l,r}|$ are bounded by a constant that depends only on the given model and on the numbers $u_{i,\pm}$. Let
\[
q_0(z)=\sum_{l=k}^{d-1}\sum_{r=1}^k a_{l,r}\varsigma^{-r}z^{l+(d-1)r}.
\]
By~\eqref{eq:WY} and since $l\ge k\ge r$, we have $\varsigma^{-r}W_i^{l+(d-1)r}=W_i^{l-r}\mathsf Y_i^r$, and this operator differs in norm by at most $(l+r)\tau$ from
\[
\mathsf X_i^{l-r}\mathsf Z_i^r=\diag(u_{i,-}^rT_i^l,0,\dots,0,u_{i,+}^rT_i^l).
\]
Hence $\|q_0(W)-\diag(U,0,\dots,0,V)\|\le\kappa\tau\sum_{l,r}|a_{l,r}|(l+r)$, and this is less than $\delta/8$ for all $U,V\in\mathcal W(E)$ if $\tau$ is small enough. We fix $\tau$, $D$, $\varsigma$ and $W$ in this way.

The polynomials $q_0$, for all $U,V\in\mathcal W(E)$, form a bounded subset of a finite-dimensional space. Their exponents are at least $k+d-1\ge2|I|+2\ge2|I'|$, and also $dD\ge2|I'|$, since $d>4|I|+2$. By Lemma~\ref{lem:small} there are a constant $c$, which does not depend on $U$ and $V$, and for all $U,V\in\mathcal W(E)$ polynomials $q_1$ with $q_1\equiv q_0$ modulo $z^{dD}$, $|q_1|_1\le c$ and $\sup_\Sigma|q_1|\le\min(\varepsilon,\delta/8)$. So $q_1\in z^{2|I'|}\C[z]$, and $q_1(W)=q_0(W)$ because $W^{dD}=0$. Let $\theta>0$ with $c\theta<\delta/8$, and let $I'$, $R$, $M$ and $S'$ be as in~(c). Then $\|q_1(M)\|\le\delta/8$, since $M$ is normal. So $\|q_1(W\oplus M)-\Delta(U,V)\|\le\delta/8$, and by~\eqref{eq:price} $\|q_1(S')-\Delta(U,V)\|<\delta/4$. In particular $\|q_1(S')\|\le1+\delta/4$, and $q=q_1/(1+\delta/4)$ has the properties in~\eqref{eq:lift}.
\end{proof}

\section{Four kinds of steps}\label{sec:steps}

We describe four ways to pass from a model on $E$ to a model on a larger space $E'=E^D\oplus R$. By a birth step a new block is introduced; by a graph step the blocks are enlarged such that certain sums of blocks almost contain $E$; a test step gives a lower bound that is used to exclude other invariant subspaces; and a normal step gives the prescribed spectrum.

Let a model over $I$ on a space $E$ be given, and let $o,\omega\notin I$. We put $A_o=0$ and $A_\omega=E$. In this section $D$, $W$, $W_i$ and $L_i$ are as in Proposition~\ref{prop:lift}, for $I^-=\emptyset$ if nothing else is said, and $m=dD$ is the dimension of the spaces $A_i^D$.

We use the following remark. If an operator $S^0$ on a space $E'=\dot\sum_iA'_i$ leaves the subspaces $A'_i$ invariant and is nilpotent there, then there are operators $S'$ arbitrarily close to $S^0$ that leave the $A'_i$ invariant and are nilpotent and cyclic there.

For $0<\mu<1-\|W\|$ let $F=\C^m$ with the standard basis $\mathbf e_0,\dots,\mathbf e_{m-1}$, and let $K\mathbf e_l=\lambda\mathbf e_{l+1}$ for $l<m-1$ and $K\mathbf e_{m-1}=0$, where $0<\lambda<\mu/2$. For every $i\in I$ there is a bijective linear map $\Psi_i:F\to A_i^D$ with $W\Psi_i=\Psi_iK$, because $W_i$ and $K$ are nilpotent and cyclic; and $\Psi_i$ may be replaced by a positive multiple.

\subsection{Birth step}\label{ss:birth}
In this step a new block is introduced. Its position is determined by two elements $i^-,i^+$ of $I\cup\{o,\omega\}$, which we call the \emph{parents} of the new block. The step is a variant of the splitting step in \cite[Section~4.1]{Tom26c}; the reversed blocks are new.

\begin{lemma}\label{lem:birth}
Let $i^-,i^+\in I\cup\{o,\omega\}$, and let $J^\pm\subseteq I$ be the set with $A_{i^\pm}=E[J^\pm]$, that is, $J^\pm=\emptyset$ if $i^\pm=o$, $J^\pm=\{i^\pm\}$ if $i^\pm\in I$, and $J^\pm=I$ if $i^\pm=\omega$. Let $D$ and $W$ be as in Proposition~\ref{prop:lift} for $I^-=J^-\setminus J^+$. Let $w\notin I\cup\{o,\omega\}$, $I'=I\cup\{w\}$, $0<\mu<1-\|W\|$ and $\beta>0$. There are a finite-dimensional space $R$ and a model $(E';(A'_i)_{i\in I'};S')$ on $E'=E^D\oplus R$ with $\|S'-W\oplus0_R\|<\mu$ such that $A'_i=A_i^D\oplus G_i$ with $G_i\subseteq R$ for $i\in I$, and the following holds.
\begin{enumerate}[label=(\alph*)]
\item $x_0\in A_{i^-}$ and $x_{D-1}\in A_{i^+}$ for all $x\in A'_w$.
\item $\dist\bigl((g,0,\dots,0,g';0),A'_w\bigr)\le\beta(\|g\|+\|g'\|)$ for all $g\in A_{i^-}$ and $g'\in A_{i^+}$.
\item For $x\in E$ we have $P_{A'_i}\iota x=\iota P_{A_i}x$ for $i\in I$ and
\[
\bigl\|P_{A'_w}\iota x-2^{-1/2}(P_{A_{i^-}}x,0,\dots,0,P_{A_{i^+}}x;0)\bigr\|\le2\beta\|x\| .
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For $i\in J=J^-\cup J^+$ let $F_i=F$ if $i\in J^-\cap J^+$, and $F_i=\Psi_i^{-1}(L_i)$ otherwise. These spaces are invariant under $K$. Let $R$ be the orthogonal sum of the spaces $F_i$, $i\in J$, and of spaces $G_i$, $i\in I'$; for $h\in F_i$ let $(h)_i$ be the vector $h$ in the summand $F_i$ of $R$. Let $\eta>0$, $A'_i=A_i^D\oplus G_i$ for $i\in I$, and
\[
A'_w=\sum_{i\in J}\{\Psi_ih+(\eta h)_i:h\in F_i\}+G_w .
\]
The component in the summand $F_i$ of $R$ determines $h$. Hence $E'=\dot\sum_{i\in I'}A'_i$, and we choose the dimensions of the spaces $G_i$ such that all $A'_i$ have the same dimension, which is greater than $4|I'|+2$. Let $K^R$ be the operator on $R$ that acts as $K$ on every $F_i$ and as $0$ on every $G_i$. Then $W\oplus K^R$ maps $\Psi_ih+(\eta h)_i$ to $\Psi_iKh+(\eta Kh)_i$. So it leaves every $A'_i$ invariant and is nilpotent there, and its distance from $W\oplus0_R$ is less than $\mu/2$. By the remark above there is a model with $\|S'-W\oplus0_R\|<\mu$.

(a) It suffices to consider $x=\Psi_ih+(\eta h)_i$ with $i\in J$ and $h\in F_i$. Then $x_0,x_{D-1}\in A_i$. If $i\in J^-\cap J^+$, this is all we need. If $i\in J^-\setminus J^+$, then $i$ is reversed and $\Psi_ih\in L_i$, so $x_0\in A_i\subseteq A_{i^-}$ and $x_{D-1}=0$ by Proposition~\ref{prop:lift}(b). If $i\in J^+\setminus J^-$, then $x_0=0$ and $x_{D-1}\in A_i\subseteq A_{i^+}$ by Proposition~\ref{prop:lift}(a).

(b) We have $g=\sum_{i\in J^-}g^{(i)}$ and $g'=\sum_{i\in J^+}g'^{(i)}$. For $i\in J$ let $u_i\in A_i^D$ be the vector with the first entry $g^{(i)}$, the last entry $g'^{(i)}$ and all other entries $0$. Then $u_i\in\Psi_i(F_i)$ by Proposition~\ref{prop:lift}(a),(b), and $u_i+(\eta\Psi_i^{-1}u_i)_i\in A'_w$. So the distance in~(b) is at most $\eta\sum_{i\in J}\|\Psi_i^{-1}\|\|u_i\|\le\eta\max_i\|\Psi_i^{-1}\|\,\kappa\,(\|g\|+\|g'\|)$, and it suffices to choose $\eta$ small.

(c) The first formula is clear, since $A'_i$ is the orthogonal sum of $A_i^D$ and a subspace of $R$. By~(a) $A'_w$ is contained in the subspace of all $x'\in E'$ with $x'_0\in A_{i^-}$ and $x'_{D-1}\in A_{i^+}$. The orthogonal projection of $\iota x$ onto this subspace is $u=2^{-1/2}(P_{A_{i^-}}x,0,\dots,0,P_{A_{i^+}}x;0)$. So $P_{A'_w}\iota x=P_{A'_w}u$, and by~(b) $\|P_{A'_w}\iota x-u\|=\dist(u,A'_w)\le2\beta\|x\|$.
\end{proof}

By~(c) we have for $x\in E$
\begin{equation}\label{eq:mean}
\bigl\|\iota^*P_{A'_w}\iota x-\tfrac12(P_{A_{i^-}}+P_{A_{i^+}})x\bigr\|\le2\beta\|x\| .
\end{equation}

\subsection{Graph step}
This step is taken from \cite[Section~4.2]{Tom26c} and goes back to Liu and Guo \cite{LG26}; part~(c) of the lemma is new.

\begin{lemma}\label{lem:graph}
Let $\cT$ be a nonempty set of nonempty subsets of $I$, let $I^*$ be the set of all $i\in I$ with $\{i\}\notin\cT$, and let $0<\mu<1-\|W\|$ and $0<\beta\le1$. There are a finite-dimensional space $R$ and a model $(E';(A'_i)_{i\in I};S')$ on $E'=E^D\oplus R$ with $\|S'-W\oplus0_R\|<\mu$ and $A_i^D\subseteq A'_i$ for $i\in I$ such that the following holds.
\begin{enumerate}[label=(\alph*)]
\item If $J\in\cT$ and $x\in E$, then $\dist(\iota x,E'[J])\le\beta\|x\|$.
\item For every $i\in I^*$ there is an operator $\Pi_i:E'\to E$ with $\Pi_i\iota=1$, $\|\Pi_i-\iota^*\|\le\beta$ and $\Pi_iA'_i\subseteq A_i$.
\item $\|P_{A'_i}\iota x-\iota P_{A_i}x\|\le\beta\|x\|$ for $i\in I^*$ and $x\in E$.
\end{enumerate}
\end{lemma}

\begin{proof}
For every pair $t=(k,J)$ with $k\in I$ and $J\in\cT$ fix an enumeration $J=\{j_1,\dots,j_r\}$, and let $b$ be the number of these pairs. Let $\beta'=\beta^2/2$. We may assume that $\|\Psi_k\|\le\beta'/b$ for all $k$. Then let $\eta\in(0,1)$ with $\eta\kappa\|\Psi_k^{-1}\|\le\beta$ for all $k$. Let $R$ be the orthogonal sum of copies $F_{t,u}$ of $F$, one for each pair $t=(k,J)$ and each $u$ with $1\le u\le|J|$, and of spaces $G_j$, $j\in I$; let $(h)_{t,u}$ be the vector $h\in F$ in the copy $F_{t,u}$. For $t=(k,J)$ put
\[
\mathsf U_{t,1}(h)=\Psi_kh+(\eta_1h)_{t,1},\qquad\mathsf U_{t,u}(h)=-(h)_{t,u-1}+(\eta_uh)_{t,u}\quad(1<u\le r),
\]
where $\eta_u=1$ for $u<r$ and $\eta_r=\eta$. Then $\sum_u\mathsf U_{t,u}(h)=\Psi_kh+(\eta h)_{t,r}$. For $j\in I$ let $A'_j$ be the sum of $A_j^D$, of the spaces $\mathsf U_{t,u}(F)$ with $j_u=j$ and of $G_j$. For each $t$ the components in $F_{t,r},\dots,F_{t,1}$ determine successively the vectors $h$ in the summands $\mathsf U_{t,r}(F),\dots,\mathsf U_{t,1}(F)$. So $E'=\dot\sum_jA'_j$, and with suitable spaces $G_j$ all $A'_j$ have the same dimension, which is greater than $4|I|+2$. The operator $S'$ is found as in the proof of Lemma~\ref{lem:birth}, since $(W\oplus K^R)\mathsf U_{t,u}(h)=\mathsf U_{t,u}(Kh)$.

(a) For $k\in I$, $t=(k,J)$ and $h=\Psi_k^{-1}\iota x^{(k)}$ the vector $\sum_u\mathsf U_{t,u}(h)\in E'[J]$ has distance at most $\eta\|h\|$ from $\iota x^{(k)}$. Summation over $k$ gives~(a), since $\sum_k\|x^{(k)}\|\le\kappa\|x\|$.

(b) Let $Q:E'\to E^D$ be the linear map that is the identity on $E^D$, maps $(h)_{t,1}$ to $-\Psi_kh$ for all $t=(k,J)$ with $j_1=i$, and vanishes on all other $F_{t,u}$ and on the spaces $G_j$. Let $\Pi_i=\iota^*Q$, where $\iota^*$ is restricted to $E^D$. Then $\Pi_i\iota=1$ and $\|\Pi_i-\iota^*\|\le\sum_t\|\Psi_k\|\le\beta'$. Let $i=j_u$ for some $t=(k,J)$. If $u=1$, then $r\ge2$, because $J\ne\{i\}$; so $\eta_1=1$ and $Q\mathsf U_{t,1}(h)=\Psi_kh-\Psi_kh=0$. If $u>1$, then $j_1\ne i$ and $Q\mathsf U_{t,u}(h)=0$. So $QA'_i\subseteq A_i^D$ and $\Pi_iA'_i\subseteq A_i$.

(c) Let $x'=P_{A'_i}\iota x$ and $x_i=P_{A_i}x$. Since $\Pi_ix'\in A_i$, we have $\|x-x_i\|\le\|x-\Pi_ix'\|=\|\Pi_i(\iota x-x')\|\le(1+\beta')\|\iota x-x'\|$. Since $\iota x_i\in A_i^D\subseteq A'_i$, we have $\|x-x_i\|^2=\|\iota x-x'\|^2+\|x'-\iota x_i\|^2$. So $\|x'-\iota x_i\|^2\le(1-(1+\beta')^{-2})\|x\|^2\le2\beta'\|x\|^2=\beta^2\|x\|^2$.
\end{proof}

\subsection{Test step}\label{ss:test}
This step follows \cite{LG26} and \cite[Section~4.3]{Tom26c}, with a different set of test vectors. Here $R=0$, $E'=E^D$, $A'_i=A_i^D$ for $i\in I$, and $S'=W$. For $\tau\in(0,1]$ let $\mathcal D(\tau)$ be the set of all pairs $(f,f')\in E\times E$ with $\|f\|,\|f'\|\le1/\tau$ such that
\begin{equation}\label{eq:test}
\dist(f,E[J])\ge\tau\quad\text{or}\quad\|P_{E[J]}f'\|\ge\tau\qquad\text{for every }J\subseteq I .
\end{equation}

\begin{lemma}\label{lem:test}
There is $\varpi>0$ such that for all $x,y\in E'$ with $\|x\|,\|y\|\le1/\tau$ and $(\Lambda_-x,\Lambda_+y)\in\mathcal D(\tau)$ there is $U\in\mathcal W(E')$ with $\operatorname{Re}\ip{Ux}y\ge\varpi$.
\end{lemma}

\begin{proof}
Let $(x,y)$ be such a pair, $f=\Lambda_-x$, $f'=\Lambda_+y$, and let $J$ be the set of all $j\in I$ with $f^{(j)}\ne0$. Then $f\in E[J]$. So~\eqref{eq:test} gives $P_{E[J]}f'\ne0$, and there is $j\in J$ such that $f'$ is not orthogonal to $A_j$. Since $f=\sqrt2x_0$ and $f'=\sqrt2y_{D-1}$, the component $x^{(j)}\in A_j^D$ of $x$ has a nonzero first entry, and there is $g\in A_j$ with $\ip g{y_{D-1}}\ne0$. By Proposition~\ref{prop:lift}(a) there is $q\in z^{2|I|}\C[z]$ with $q(W_j)x^{(j)}=(0,\dots,0,g)$. Let $U_0$ act as $q(W_j)$ on $A_j^D$ and as $0$ on the other blocks. Then $\ip{U_0x}y=\ip g{y_{D-1}}\ne0$, and a multiple $U$ of $U_0$ lies in $\mathcal W(E')$ and satisfies $\operatorname{Re}\ip{Ux}y>0$. For $(x',y')$ near $(x,y)$ we have $\operatorname{Re}\ip{Ux'}{y'}\ge\frac12\operatorname{Re}\ip{Ux}y$. The functions $f\mapsto\dist(f,E[J])$ and $f'\mapsto\|P_{E[J]}f'\|$ are continuous, and there are only finitely many sets $J$. So $\mathcal D(\tau)$ is compact, and the pairs $(x,y)$ in the lemma form a compact set. Hence finitely many operators $U$ suffice for all of them, and this gives $\varpi$.
\end{proof}

\subsection{Normal step}\label{ss:normal}
This step is taken from \cite[Section~4.4]{Tom26c} and follows \cite{NK26}. Let $\Xi\subseteq\Sigma$ be finite and $0<\mu\le1-\max(\|W\|,\frac18)$. There are a finite-dimensional space $R=\bigoplus_{i\in I}R_i$ with summands of the same dimension, a normal operator $M$ on $R$ with $\sigma(M)\subseteq\Sigma$ that has all elements of $\Xi$ as eigenvalues, and a model $(E';(A_i^D\oplus R_i)_{i\in I};S')$ on $E'=E^D\oplus R$ with $\|S'-W\oplus M\|<\mu$.

In the test step and in the normal step $P_{A'_i}\iota x=\iota P_{A_i}x$ for all $x\in E$ and $i\in I$.

\section{The operator}\label{sec:operator}

\subsection{The stages}\label{ss:stages}
Let $V_n$, $\nu_n$, $t_{n,z}$ and $b_{n,z}$ be as in Proposition~\ref{prop:scheme}. We construct models over finite sets $I_s$, $s\ge0$, with $I_s\subseteq I_{s+1}$. The model at stage $s+1$ is obtained from the model at stage $s$ by one of the four steps in Section~\ref{sec:steps}. The round that leads from $V_n$ to $V_{n+1}$ corresponds to the stages $s_n,\dots,s_{n+1}$ defined below; so a phase consists of several rounds, and a round of several stages. The phases are not needed any more. Let $I_0=\{*\}$ with an element $*\notin Z$. There will be stages $0=s_0<s_1<\cdots$ such that $V_n\setminus\{o,\omega\}\subseteq I_{s_n}$. Between the stages $s_n$ and $s_{n+1}$ we make the following steps, in this order.
\begin{itemize}
\item The graph step from $s_n$ to $s_n+1$. Here $\cT=\cT_n$ is the set of all nonempty subsets of $I_{s_n}$ except the sets $\{v\}$ with $v\in V_n\setminus\{o,\omega\}$.
\item The test step from $s_n+1$ to $s_n+2$ and the normal step from $s_n+2$ to $s_n+3$.
\item Finitely many birth steps, by which the elements of $V_{n+1}\setminus V_n$ are introduced one after another. For $z\in V_{n+1}\setminus V_n$ choose $l=l(z)\ge1$ and elements $z_\alpha\in V_n$, $\alpha\in\{-,+\}^l$, with $b_{n,z}=2^{-l}\sum_\alpha\delta_{z_\alpha}$. For all words $\alpha$ in the letters $-$ and $+$ of the lengths $l-1,l-2,\dots,0$, in this order, we make a birth step with the parents $z_{\alpha-}$ and $z_{\alpha+}$, and call the new element $z_\alpha$. For the empty word let $z_\alpha=z$; the elements $z_\alpha$ with $1\le|\alpha|<l$ are new symbols, which do not belong to $Z$ and are pairwise distinct for distinct $z$ and $\alpha$. We call these $2^l-1$ steps the birth steps for $z$.
\end{itemize}
When all $z\in V_{n+1}\setminus V_n$ have been introduced, we have reached stage $s_{n+1}$:
\[
s_n\xrightarrow{\text{graph}}s_n+1\xrightarrow{\text{test}}s_n+2\xrightarrow{\text{normal}}s_n+3\xrightarrow{\text{birth}}\cdots\xrightarrow{\text{birth}}s_{n+1}.
\]
So $s_{n+1}\ge s_n+3$ and $s_n\ge3n$.

For $s_n\le s<s_{n+1}$ let $\cA_s\subseteq I_s\cup\{o,\omega\}$ be the union of $V_n$ and the set of the elements that have been introduced between the stages $s_n$ and $s$. We call the elements of $\cA_s$ \emph{active} at stage $s$. So $\cA_{s_n}=V_n$. If the step from $s$ to $s+1$ is a birth step with the new element $w$, then its parents $w^-,w^+$ belong to $\cA_s$ and $\cA_{s+1}\subseteq\cA_s\cup\{w\}$. Otherwise $\cA_{s+1}\subseteq\cA_s$. The elements of $I_s\setminus\cA_s$ are not used as parents after stage $s$. We extend the definition of the ancestors in Section~\ref{sec:schemes} to all elements that are introduced in birth steps: if $w$ is introduced after stage $s_n$, let $\anc_n(w)=\anc_n(w^-)\cup\anc_n(w^+)$. For $w\in V_{N+1}\setminus V_N$, $N\ge n$, this agrees with the old definition, since $\supp b_{N,w}=\{w_\alpha:|\alpha|=l(w)\}$.

\subsection{The recursion}
Let $\tau_s=1/(s+1)$, and let $\Xi_s\subseteq\Sigma$ be finite sets such that every point of $\Sigma$ has distance at most $\tau_s$ from $\Xi_s$. The model at stage $s$ is denoted by $(E_s;(A_{i,s})_{i\in I_s};S_s)$. Let $A_{o,s}=0$ and $A_{\omega,s}=E_s$, let $\kappa_s$ be the number $\kappa$ of Section~\ref{sec:models} for $E_s$, let $\mathcal W_s=\mathcal W(E_s)$, and let
\begin{equation}\label{eq:delta}
\beta_s=2^{-s-6}\min_{0\le m\le s}\kappa_m^{-1}.
\end{equation}
The objects in the step from $E_s$ to $E_{s+1}=E_s^{D_s}\oplus R_s$ carry the index $s$, and $M_s$ is the normal operator on $R_s$. We also construct numbers $\gamma_s,e_s>0$; $\gamma_s$ will bound the distance of $T$ from the model at stage $s$, see~\eqref{eq:T}, and $e_s$ will bound the sum of the errors in~\eqref{eq:split} from the step $s$ on. Let $E_0=\C^7$ with one block, let $S_0$ be $\frac18$ times the forward shift on $E_0$, and let $e_0=1$.

When the model at stage $s$ is known (and, for $s\ge1$, the constant $c_s$ below), choose $\gamma_s>0$ with
\begin{equation}\label{eq:vs}
\begin{gathered}
\gamma_s\le\tau_s,\qquad \gamma_s\le \gamma_{s-1}/2\ \text{ and }\ c_s\gamma_s\le\tau_s\quad(s\ge1),\\
\gamma_s\,\max\bigl(\tau_s^{-1},\,\|(S_s-\zeta)^{-1}\|\bigr)\le\tfrac12\quad\text{for all }\zeta\in\C\text{ with }\dist(\zeta,\Sigma)\ge\tau_s .
\end{gathered}
\end{equation}
This is possible, because $S_s$ is nilpotent and $0\in\Sigma$. Apply Proposition~\ref{prop:lift} to the model at stage $s$ with $\gamma=\gamma_s/4$, $\delta=e_s/2$ and $\varepsilon=\tau_{s+1}$, where $I^-$ is the set in Lemma~\ref{lem:birth} if a birth step follows, and $I^-=\emptyset$ otherwise. This gives $D_s$, $W_s$, $\theta_s$ and a constant $c=:c_{s+1}$. Let $0<\mu_s<\min(\theta_s,\gamma_s/4,1-\|W_s\|)$; this is also allowed in a normal step, since $\gamma_s/4\le\frac14$. We make the step from $s$ to $s+1$ with $\mu=\mu_s$, with $\beta=\beta_s$ in the birth and graph steps, with $\tau=\tau_s$ in the test steps and with $\Xi=\Xi_s$ in the normal steps. Put $M_s=0$ if the step is not a normal step. In a test step let $\varpi_s$ be the number $\varpi$ of Lemma~\ref{lem:test}. Let $e_{s+1}=\min(e_s/2,\varpi_s\tau_s/4)$ in a test step, and $e_{s+1}=e_s/2$ otherwise. For $G\in\mathcal B(E_s)$ let
\[
\Gamma_s(G)=G^{\oplus D_s}\oplus0_{R_s},\qquad\tilde\Gamma_s(G)=G^{\oplus D_s}\oplus M_s .
\]
Then $\|S_{s+1}-\tilde\Gamma_s(S_s)\|\le \gamma_s/2$. Since $|I_{s+1}|\le|I_s|+1$, by~\eqref{eq:lift} for all $U,V\in\mathcal W_s$ there is $q\in z\C[z]$ with
\begin{equation}\label{eq:split}
\begin{gathered}
|q|_1\le c_{s+1},\qquad\sup_\Sigma|q|\le\tau_{s+1},\\
q(S_{s+1})\in\mathcal W_{s+1},\qquad\|q(S_{s+1})-\Delta_s(U,V)\|\le e_s/2\le e_s-e_{s+1}.
\end{gathered}
\end{equation}

\subsection{The limit}
We regard $E_s$ as a subspace of $E_{s+1}$ by means of the isometry $\iota_s$. In all steps $A_{i,s}^{D_s}\subseteq A_{i,s+1}$, so $A_{i,s}\subseteq A_{i,s+1}$ for $i\in I_s$. Let $\HH$ be the completion of $\bigcup_sE_s$, a separable infinite-dimensional Hilbert space, and let $P_s$ be the orthogonal projection of $\HH$ onto $E_s$. As in \cite[Section~5.2]{Tom26c} the operators $\Gamma_{m-1}\cdots\Gamma_s(G)$ and $\tilde\Gamma_{m-1}\cdots\tilde\Gamma_s(S_s)$ on $E_m$, $m\ge s$, define operators $\hat G$ and $\tilde S_s$ on $\HH$, because $\Gamma_m(G)\iota_m=\iota_mG=\tilde\Gamma_m(G)\iota_m$ for $G\in\mathcal B(E_m)$ and $\|M_m\|\le\frac18$. We have $\|\hat G\|=\|G\|$, $\hat G|_{E_s}=G$, $\|\tilde S_s\|\le1$ and $\tilde S_s|_{E_s}=S_s$. Since $\|\tilde S_{s+1}-\tilde S_s\|=\|S_{s+1}-\tilde\Gamma_s(S_s)\|\le\gamma_s/2$ and $\gamma_{s+1}\le\gamma_s/2$, the limit
\begin{equation}\label{eq:T}
T=\lim_s\tilde S_s\quad\text{exists in norm, and}\quad\|T-\tilde S_s\|\le \gamma_s,\quad\|T\|\le1 .
\end{equation}

\begin{lemma}\label{lem:cert}
Let $s\ge1$, and let $q$ be a polynomial with $|q|_1\le c_s$ and $\sup_\Sigma|q|\le\tau_s$. Then $\|\widehat{q(S_s)}-q(T)\|\le2\tau_s$.
\end{lemma}

\begin{proof}
This is \cite[Lemma~5.1]{Tom26c}. By~\eqref{eq:price}, \eqref{eq:T} and~\eqref{eq:vs}, $\|q(\tilde S_s)-q(T)\|\le c_s\gamma_s\le\tau_s$. Let $\mathsf Y_m$ be the restriction of $q(\tilde S_s)-\widehat{q(S_s)}$ to $E_m$, $m\ge s$. Then $\mathsf Y_s=0$ and $\mathsf Y_{m+1}=\mathsf Y_m^{\oplus D_m}\oplus q(M_m)$, and $\|q(M_m)\|\le\sup_\Sigma|q|$, as $M_m$ is normal with $\sigma(M_m)\subseteq\Sigma$. So $\|\mathsf Y_m\|\le\tau_s$ for all $m$.
\end{proof}

\subsection{The projections onto the blocks}\label{ss:proj}
For $i\in I_s\cup\{o,\omega\}$ let $p_{i,s}$ be the orthogonal projection of $\HH$ onto $A_{i,s}$. So $p_{o,s}=0$ and $p_{\omega,s}=P_s$. By Lemma~\ref{lem:birth}(c), Lemma~\ref{lem:graph}(c) and the last sentence of Section~\ref{sec:steps} we have
\begin{equation}\label{eq:old}
\|p_{i,s+1}x-p_{i,s}x\|\le\beta_s\|x\|\qquad(i\in\cA_s,\ x\in E_s).
\end{equation}
For $i=o$ and $i=\omega$ this is trivial, and in the graph step from $s=s_n$ to $s+1$ the set $I^*$ is $V_n\setminus\{o,\omega\}=\cA_s\setminus\{o,\omega\}$. If the step from $s$ to $s+1$ is a birth step with the new element $w$, then by~\eqref{eq:mean}
\begin{equation}\label{eq:new}
\bigl\|P_sp_{w,s+1}x-\tfrac12(p_{w^-,s}+p_{w^+,s})x\bigr\|\le2\beta_s\|x\|\qquad(x\in E_s).
\end{equation}
Let $\bar\beta_s=2\sum_{l\ge s}\beta_l$. Then $\bar\beta_s\le2^{-s-4}\min_{m\le s}\kappa_m^{-1}$. Since $\kappa_{s_n}\ge|I_{s_n}|\ge|V_n|-1\ge|V_n|/2$ and $s_n\ge3n$,
\begin{equation}\label{eq:bardelta}
\bar\beta_{s_n}\le2^{-s_n-4}\kappa_{s_n}^{-1}\le2^{-n-3}/|V_n| .
\end{equation}

\begin{lemma}\label{lem:position}
Let $z\in V_{n+1}$ and $s_n\le s\le s_{n+1}$. If $z\notin V_n$, suppose that no birth step for $z$ has been made before stage $s$. Then
\[
\Bigl\|P_sp_{z,s_{n+1}}x-\sum_{v\in V_n}b_{n,z}(v)\,p_{v,s}x\Bigr\|\le\bar\beta_s\|x\|\qquad(x\in E_s).
\]
\end{lemma}

\begin{proof}
If $z\in V_n$, then $b_{n,z}=\delta_z$, and the claim follows from~\eqref{eq:old}. Let $z\notin V_n$, and let $z_\alpha$ be the elements used for $z$, where $\alpha$ is a word of length $|\alpha|\le l=l(z)$. We show that
\[
\Bigl\|P_sp_{z_\alpha,s'}x-2^{|\alpha|-l}\sum_{|\alpha'|=l-|\alpha|}p_{z_{\alpha\alpha'},s}x\Bigr\|\le2\sum_{s\le i<s'}\beta_i\,\|x\|
\]
for $s\le s'\le s_{n+1}$ and all $\alpha$ such that $z_\alpha$ has been introduced before or at stage $s'$. For $s'=s$ this concerns only the words of length $l$, and both sides are $0$. Suppose that it holds for $s'<s_{n+1}$. If $z_\alpha$ is not new at stage $s'+1$, we use~\eqref{eq:old}. If it is new, we use~\eqref{eq:new}, $P_s=P_sP_{s'}$ and the claim for $z_{\alpha-}$ and $z_{\alpha+}$ at stage $s'$. For $s'=s_{n+1}$ and the empty word we get the lemma.
\end{proof}

\section{The subspaces}\label{sec:spaces}

\subsection{The operators \texorpdfstring{$\Phi(y)$}{Phi(y)}}
For $y\in X$ and $n\ge0$ let
\[
\Phi_n(y)=\sum_{v\in V_n}\nu_n(y)(v)\,p_{v,s_n}.
\]
So $0\le\Phi_n(y)\le1$, and $\Phi_n(v)=p_{v,s_n}$ for $v\in V_n$ by~\ref{s1}.

\begin{lemma}\label{lem:Phi}
There are operators $\Phi(y)$, $y\in X$, on $\HH$ with $0\le\Phi(y)\le1$ and the following properties.
\begin{enumerate}[label=(\alph*)]
\item $\|P_{s_n}\Phi_m(y)x-\Phi_n(y)x\|\le2^{-n-1}|V_n|^{-1}\|x\|$ and $\|P_{s_n}\Phi(y)x-\Phi_n(y)x\|\le2^{-n-1}|V_n|^{-1}\|x\|$ for $y\in X$, $m\ge n\ge0$ and $x\in E_{s_n}$.
\item $\Phi_n(y)\to\Phi(y)$ strongly for every $y\in X$, and $y\mapsto\Phi(y)$ is continuous for the weak operator topology.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\varepsilon_n=\bar\beta_{s_n}+\eta_n$, where $\eta_n=2^{-n-3}/|V_n|$ is the number in~\ref{s2}. By~\eqref{eq:bardelta} $\varepsilon_n\le2^{-n-2}/|V_n|$. We show first that
\begin{equation}\label{eq:onestep}
\|P_{s_n}\Phi_{n+1}(y)x-\Phi_n(y)x\|\le\varepsilon_n\|x\|\qquad(y\in X,\ x\in E_{s_n}).
\end{equation}
Let $t_z=t_{n,z}(y)$ for $z\in V_{n+1}$. By~\ref{s1} and Lemma~\ref{lem:position} for $s=s_n$ the vector $P_{s_n}\Phi_{n+1}(y)x$ differs by at most $\bar\beta_{s_n}\|x\|$ from
\[
\Bigl(1-\sum_zt_z\Bigr)\Phi_n(y)x+\sum_zt_z\sum_{v\in V_n}b_{n,z}(v)\,p_{v,s_n}x,
\]
and by~\ref{s2} this vector differs by at most $\eta_n\|x\|$ from $\Phi_n(y)x$.

If $x\in E_{s_n}$ and $l\ge n$, then $x\in E_{s_l}$ and $P_{s_n}=P_{s_n}P_{s_l}$. So summation of~\eqref{eq:onestep} gives the first estimate in~(a), because $\sum_{l\ge n}\varepsilon_l\le2^{-n-1}/|V_n|$. It follows that for $x,x'\in\bigcup_sE_s$ the numbers $\ip{\Phi_m(y)x}{x'}$ converge as $m\to\infty$, uniformly in $y\in X$. Since $\nu_m$ is continuous, $\ip{\Phi_m(y)x}{x'}$ is a continuous function of $y$, and so is the limit. As $\|\Phi_m(y)\|\le1$ and $\bigcup_sE_s$ is dense, there are operators $\Phi(y)$ with $\Phi_m(y)\to\Phi(y)$ in the weak operator topology, $0\le\Phi(y)\le1$, and $y\mapsto\Phi(y)$ is continuous for this topology. The second estimate in~(a) follows from the first one. For $x\in\bigcup_sE_s$ and large $n$
\[
\|\Phi(y)x-\Phi_n(y)x\|\le\|(1-P_{s_n})\Phi(y)x\|+2^{-n-1}\|x\|\longrightarrow0,
\]
and this gives the strong convergence.
\end{proof}

By definition $\Phi_n(o)=0$ and $\Phi_n(\omega)=P_{s_n}$, so $\Phi(o)=0$ and $\Phi(\omega)=1$. If $y\in X\setminus Z$ and $m$ is as in~\ref{s3}, then $\Phi_n(y)=\sum_{u\in V_m}\nu_m(y)(u)\Phi_n(u)$ for $n\ge m$. Hence
\begin{equation}\label{eq:mixture}
\Phi(y)=\sum_{u\in V_m}\nu_m(y)(u)\,\Phi(u)\qquad(y\in X\setminus Z),
\end{equation}
and at least two of the coefficients are positive.

The idea of the next proof is as follows. If $x\in E_{s_n}$ and $z\ne z'$ in $V_{n+1}$, then the components of $p_{z,s_{n+1}}x$ and $p_{z',s_{n+1}}x$ that are orthogonal to $E_{s_n}$ are almost orthogonal to each other. So in a round with $\sum_zt_{n,z}(a)=1$ the number $\mathsf v_n$ in~\eqref{eq:variance}, which vanishes if $\Phi_n(a)$ is a projection, is multiplied by at most about $1-\sum_zt_{n,z}(a)^2$.

\begin{lemma}\label{lem:proj}
If $a\in Z$, then $\Phi(a)$ is an orthogonal projection.
\end{lemma}

\begin{proof}
Let $x\in E_{s_m}$ with $\|x\|=1$, and for $n\ge m$ let
\begin{equation}\label{eq:variance}
\mathsf v_n=\ip{\Phi_n(a)x}x-\|\Phi_n(a)x\|^2=\sum_{v\in V_n}\nu_n(a)(v)\,\|p_{v,s_n}x-\Phi_n(a)x\|^2 .
\end{equation}
By Lemma~\ref{lem:Phi}(b) $\mathsf v_n$ tends to $\ip{\Phi(a)x}x-\|\Phi(a)x\|^2$. We show that $\mathsf v_n\to0$. Then $\ip{(\Phi(a)-\Phi(a)^2)x}x=0$ for all $x$ in the dense subspace $\bigcup_sE_s$, and $\Phi(a)=\Phi(a)^2$ because $\Phi(a)-\Phi(a)^2\ge0$.

Let $\varepsilon_n=\bar\beta_{s_n}+\eta_n$ as above. By~\eqref{eq:onestep} we have $|\ip{\Phi_{n+1}(a)x}x-\ip{\Phi_n(a)x}x|\le\varepsilon_n$ and $\|\Phi_{n+1}(a)x\|\ge\|\Phi_n(a)x\|-\varepsilon_n$, so
\begin{equation}\label{eq:mono}
\mathsf v_{n+1}\le\mathsf v_n+3\varepsilon_n\qquad(n\ge m).
\end{equation}
Now let $n\ge m$ be in the set $\mathsf N(a)$ in~\ref{s5}, and let $t_z=t_{n,z}(a)$ and $\lambda_n=\sum_zt_z^2$. For $z\in V_{n+1}$ put
\[
x_z=p_{z,s_{n+1}}x,\qquad y_z=\sum_{v\in V_n}b_{n,z}(v)\,p_{v,s_n}x\in E_{s_n}.
\]
Then $\Phi_{n+1}(a)x=\sum_zt_zx_z$, since $\sum_zt_z=1$. We claim that
\begin{equation}\label{eq:gram}
\|x_z\|^2\ge\ip{y_z}x-\bar\beta_{s_n},\qquad|\ip{x_z}{x_{z'}}-\ip{y_z}{y_{z'}}|\le4\bar\beta_{s_n}\quad(z\ne z').
\end{equation}
The first estimate follows from Lemma~\ref{lem:position} for $s=s_n$, since $\|x_z\|^2=\ip{x_z}x=\ip{P_{s_n}x_z}x$. For the second one we may assume that $z'$ is not introduced before $z$, where the elements of $V_n$ count as introduced before those of $V_{n+1}\setminus V_n$.

\emph{Case 1: $z,z'\in V_n$.} Then $\|x_z-y_z\|,\|x_{z'}-y_{z'}\|\le\bar\beta_{s_n}$ by~\eqref{eq:old}, and the estimate is clear.

\emph{Case 2: $z'\notin V_n$.} Let $s$ be the stage before the first birth step for $z'$. So $z\in\cA_s$, and $x'_z=p_{z,s}x\in E_s$ is defined. By~\eqref{eq:old} we have $\|x_z-x'_z\|\le\bar\beta_{s_n}$. By Lemma~\ref{lem:position} for $z'$ and stage $s$ and by~\eqref{eq:old}
\[
\|P_sx_{z'}-y_{z'}\|\le\bar\beta_s+\sum_{s_n\le l<s}\beta_l\le\bar\beta_{s_n}.
\]
Since $x'_z\in E_s$ and $y_{z'}\in E_{s_n}$, it follows that $\ip{x_{z'}}{x_z}$ differs by at most $2\bar\beta_{s_n}$ from $\ip{y_{z'}}{x'_z}=\ip{y_{z'}}{P_{s_n}x'_z}$. Finally $\|P_{s_n}x'_z-y_z\|\le\|x'_z-x_z\|+\|P_{s_n}x_z-y_z\|\le2\bar\beta_{s_n}$, and~\eqref{eq:gram} is proved.

If $t_z>0$, then $\|y_z-\Phi_n(a)x\|\le\eta_n$ by~\ref{s2}. So~\eqref{eq:gram} gives
\[
\|\Phi_{n+1}(a)x\|^2=\sum_zt_z^2\|x_z\|^2+\sum_{z\ne z'}t_zt_{z'}\ip{x_z}{x_{z'}}\ge\lambda_n\ip{\Phi_n(a)x}x+(1-\lambda_n)\|\Phi_n(a)x\|^2-4\varepsilon_n,
\]
and hence $\mathsf v_{n+1}\le(1-\lambda_n)\mathsf v_n+5\varepsilon_n$ for $n\in\mathsf N(a)$, $n\ge m$. Together with~\eqref{eq:mono} we get
\[
\mathsf v_N\le\prod_{n\in\mathsf N(a),\ n_0\le n<N}(1-\lambda_n)+5\sum_{n\ge n_0}\varepsilon_n\qquad(N>n_0\ge m).
\]
By~\ref{s5} the product tends to $0$ as $N\to\infty$. So $\limsup_N\mathsf v_N\le5\sum_{n\ge n_0}\varepsilon_n$ for all $n_0\ge m$, and $\mathsf v_N\to0$.
\end{proof}

For $a\in Z$ let $\HH_a$ be the range of $\Phi(a)$; so $P_{\HH_a}=\Phi(a)$, $\HH_o=0$ and $\HH_\omega=\HH$.

\begin{lemma}\label{lem:an}
Let $a\in Z$.
\begin{enumerate}[label=(\alph*)]
\item There are $a_n\in\supp\nu_n(a)$, $n\ge0$, such that $p_{a_n,s_n}\to P_{\HH_a}$ strongly.
\item If $u_n\in A_{a_n,s_n}$ and a subsequence of $(u_n)$ converges weakly to $u$, then $u\in\HH_a$.
\item $\HH_a\in\Lat T$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $x_1,x_2,\dots$ be unit vectors in $\bigcup_sE_s$ whose linear span is dense in $\HH$. By the proof of Lemma~\ref{lem:proj} the numbers $\sum_v\nu_n(a)(v)\|p_{v,s_n}x_j-\Phi_n(a)x_j\|^2$ tend to $0$ as $n\to\infty$ for every $j$; they are defined for all $n$ and bounded by $4$. So the numbers
\[
\sum_{v\in V_n}\nu_n(a)(v)\sum_{j\ge1}2^{-j}\|p_{v,s_n}x_j-\Phi_n(a)x_j\|^2
\]
tend to $0$. Choose $a_n\in\supp\nu_n(a)$ such that the inner sum for $v=a_n$ is not larger than this weighted mean. Then $\|p_{a_n,s_n}x_j-\Phi_n(a)x_j\|\to0$ for all $j$, and the claim follows from Lemma~\ref{lem:Phi}(b).

(b) A weakly convergent subsequence is bounded. For $x\in\HH$ we have $\ip{u_n}x=\ip{u_n}{p_{a_n,s_n}x}$, and along the subsequence this tends to $\ip u{P_{\HH_a}x}$ by~(a). So $u=P_{\HH_a}u$.

(c) Let $x\in\HH_a$ and $x_n=p_{a_n,s_n}x$. Then $x_n\to x$ and $S_{s_n}x_n\in A_{a_n,s_n}$. By~\eqref{eq:T} $S_{s_n}x_n=\tilde S_{s_n}x_n\to Tx$, and $Tx\in\HH_a$ by~(b).
\end{proof}

\subsection{Intersections and sums}
For $K\subseteq V_n$ let $E_{s_n}[K]=\sum_{v\in K}A_{v,s_n}$; so $E_{s_n}[K]=E_{s_n}$ if $\omega\in K$.

\begin{lemma}\label{lem:retract}
Let $a\in Z$ and $n\ge0$. There is an operator $\Pi:\HH\to E_{s_n}$ with $\Pi x=x$ for $x\in E_{s_n}$, $\|\Pi-P_{s_n}\|\le2^{-s_n-4}\kappa_{s_n}^{-1}$ and $\Pi\HH_a\subseteq E_{s_n}[\Anc_n(a)]$.
\end{lemma}

\begin{proof}
For $s\ge s_n$ and $w\in\cA_s$ we construct operators $\Pi_{w,s}:E_s\to E_{s_n}$ such that
\begin{equation}\label{eq:retr}
\begin{gathered}
\Pi_{w,s}x=x\ \ (x\in E_{s_n}),\qquad\|\Pi_{w,s}-P_{s_n}|_{E_s}\|\le2\sum_{s_n\le l<s}\beta_l,\\
\Pi_{w,s}A_{w,s}\subseteq E_{s_n}[\anc_n(w)].
\end{gathered}
\end{equation}
For $s=s_n$ let $\Pi_{w,s}$ be the identity. Suppose that these operators are known for stage $s$, and let $w\in\cA_{s+1}$. Let $\Lambda_\pm:E_{s+1}\to E_s$ be the maps of Section~\ref{sec:models}, so that $\iota_s^*=\frac12(\Lambda_-+\Lambda_+)$ is the orthogonal projection onto $E_s$.
\begin{itemize}
\item If the step from $s$ to $s+1$ is a birth step and $w$ is the new element, let $\Pi_{w,s+1}=\frac12(\Pi_{w^-,s}\Lambda_-+\Pi_{w^+,s}\Lambda_+)$. For $x\in A_{w,s+1}$ we have $\Lambda_\pm x\in A_{w^\pm,s}$ by Lemma~\ref{lem:birth}(a), so $\Pi_{w,s+1}x\in E_{s_n}[\anc_n(w)]$. The estimate in~\eqref{eq:retr} holds because $\frac12(\|\Lambda_-x\|+\|\Lambda_+x\|)\le\|x\|$ by~\eqref{eq:energy}.
\item If the step is a graph step and $w\ne o,\omega$, let $\Pi_{w,s+1}=\Pi_{w,s}\Pi_w$ with the operator $\Pi_w$ of Lemma~\ref{lem:graph}(b). Since $\|\Pi_{w,s}\|\le1+2\sum_l\beta_l\le2$, the bound in~\eqref{eq:retr} increases by at most $2\beta_s$.
\item In all other cases let $\Pi_{w,s+1}=\Pi_{w,s}\iota_s^*$. We have $\iota_s^*A_{w,s+1}\subseteq A_{w,s}$; this is trivial for $w=o$ and $w=\omega$, and for the other $w$ the space $A_{w,s+1}$ is the orthogonal sum of $A_{w,s}^{D_s}$ and a subspace of $R_s$.
\end{itemize}
In all cases $\Lambda_\pm x=\iota_s^*x=x$ for $x\in E_{s_n}$, and in the second case $\Pi_wx=x$; so the first property holds.

Let $a_N$ be as in Lemma~\ref{lem:an}(a). For $N\ge n$ the operators $\Pi_{a_N,s_N}P_{s_N}:\HH\to E_{s_n}$ are uniformly bounded, $E_{s_n}$ has finite dimension, and $\HH$ is separable. So a subsequence converges strongly to an operator $\Pi$. The first two properties of $\Pi$ are clear, since $2\sum_{l\ge s_n}\beta_l=\bar\beta_{s_n}$. If $x\in\HH_a$, then $p_{a_N,s_N}x\to x$, and $\Pi x$ is the limit of a subsequence of $\Pi_{a_N,s_N}p_{a_N,s_N}x\in E_{s_n}[\anc_n(a_N)]\subseteq E_{s_n}[\Anc_n(a)]$.
\end{proof}

\begin{proposition}\label{prop:Ha}
\leavevmode
\begin{enumerate}[label=(\alph*)]
\item If $a\in Z\setminus\{o\}$, then $\dim\HH_a=\infty$. If $a\in Z\setminus\{\omega\}$, then $\HH_a$ has infinite codimension.
\item If $a\ne b$ in $Z\setminus\{o,\omega\}$, then $\HH_a\cap\HH_b=0$, and $\HH_a+\HH_b$ is dense in $\HH$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $a\ne o$. We may also assume that $a\ne\omega$. Since $\Anc_n(o)=\{o\}$ and $\Anc_n(\omega)=\{\omega\}$, we have $o,\omega\notin\Anc_n(a)$ for all large $n$ by~\ref{s4}. Fix such an $n$. There is $v\in V_n$ with $\nu_n(a)(v)\ge1/|V_n|$, and $v\in\supp\nu_n(a)\subseteq\Anc_n(a)$. For $x\in A_{v,s_n}$ we have $\ip{\Phi_n(a)x}x\ge|V_n|^{-1}\|x\|^2$, and by Lemma~\ref{lem:Phi}(a) $\ip{\Phi(a)x}x\ge(1-2^{-n-1})|V_n|^{-1}\|x\|^2$. So $P_{\HH_a}$ is injective on $A_{v,s_n}$, and $\dim\HH_a\ge\dim A_{v,s_n}$. The dimension of the blocks at stage $s$ tends to $\infty$ as $s\to\infty$, since it is multiplied by at least $D_s\ge2$ in every step. Hence $\dim\HH_a=\infty$.

Let $a\ne\omega$, and let $n$ be so large that $\omega\notin\Anc_n(a)$. If $x\in A_{*,s_n}\cap\HH_a$, then $x=\Pi x\in E_{s_n}[\Anc_n(a)]$ for the operator $\Pi$ of Lemma~\ref{lem:retract}. This is a sum of blocks with indices different from $*$, so $x=0$. Hence $\HH_a$ has codimension at least $\dim A_{*,s_n}$.

(b) By~\ref{s4} for all sufficiently large $n$
\begin{equation}\label{eq:disj}
\Anc_n(a)\cap\Anc_n(b)=\emptyset\quad\text{and}\quad o,\omega\notin\Anc_n(a)\cup\Anc_n(b).
\end{equation}

\emph{Intersections.} Let $x\in\HH_a\cap\HH_b$, let $n$ satisfy~\eqref{eq:disj}, and let $i\in I_{s_n}$. Then $i\notin\Anc_n(a)$ or $i\notin\Anc_n(b)$. In the first case let $\Pi$ be the operator of Lemma~\ref{lem:retract} for $a$. The component of $\Pi x$ in the block $A_{i,s_n}$ is $0$. So the norm of the component of $P_{s_n}x$ in this block is at most $\|\pi_i\|\,2^{-s_n-4}\kappa_{s_n}^{-1}\|x\|$, where $\pi_i$ is the projection $y\mapsto y^{(i)}$ of $E_{s_n}$. In the second case we use the operator for $b$. Summation over $i$ gives $\|P_{s_n}x\|\le2^{-s_n-4}\|x\|$. For $n\to\infty$ we get $x=0$.

\emph{Sums.} Let $n$ satisfy~\eqref{eq:disj}, let $x\in E_{s_n}$ with $\|x\|=1$, and let $\kappa'=\kappa_{s_n+1}$. For $s>s_n$ put $\vartheta_s=\beta_{s_n}+4\kappa'\sum_{s_n<l<s}\beta_l$. We show by induction on $s$ that
\begin{equation}\label{eq:sum}
\begin{gathered}
\text{if }i,j\in\cA_s,\ \anc_n(i)\cap\anc_n(j)=\emptyset\text{ and }o,\omega\notin\anc_n(i)\cup\anc_n(j),\text{ then there are}\\
u\in A_{i,s},\ u'\in A_{j,s}\quad\text{with}\quad\|u\|,\|u'\|\le\kappa'\ \text{ and }\ \|x-u-u'\|\le\vartheta_s .
\end{gathered}
\end{equation}
Let $s=s_n+1$. Then $\cA_s=V_n$, and $i\ne j$ are elements of $V_n\setminus\{o,\omega\}$. So $\{i,j\}\in\cT_n$, and by Lemma~\ref{lem:graph}(a) the distance of $x$ from $A_{i,s}+A_{j,s}$ is at most $\beta_{s_n}$. Let $u+u'$ be the nearest point. Its norm is at most $1$, so $\|u\|,\|u'\|\le\kappa_s=\kappa'$.

Suppose that~\eqref{eq:sum} holds for $s$. If the step from $s$ to $s+1$ is not a birth step, then~\eqref{eq:sum} holds for $s+1$ with the same vectors, since $\cA_{s+1}\subseteq\cA_s$ and $A_{i,s}\subseteq A_{i,s+1}$. Let it be a birth step with the new element $w$. For $i\in\cA_{s+1}$ let $i^-=i^+=i$ if $i\ne w$, and let $i^\pm=w^\pm$ if $i=w$. Then $\anc_n(i^\pm)\subseteq\anc_n(i)$. We apply~\eqref{eq:sum} to the pairs $(i^-,j^-)$ and $(i^+,j^+)$ and obtain vectors $u_-,u'_-$ and $u_+,u'_+$. Let $\tilde u=2^{-1/2}(u_-,0,\dots,0,u_+;0)$ and $\tilde u'=2^{-1/2}(u'_-,0,\dots,0,u'_+;0)$ in $E_{s+1}$. Then $\|\tilde u\|,\|\tilde u'\|\le\kappa'$ and $\|x-\tilde u-\tilde u'\|\le\vartheta_s$. If $i\ne w$, then $\tilde u\in A_{i,s}^{D_s}\subseteq A_{i,s+1}$; if $i=w$, then $\dist(\tilde u,A_{i,s+1})\le2\beta_s\kappa'$ by Lemma~\ref{lem:birth}(b). The same holds for $\tilde u'$. The points of $A_{i,s+1}$ and $A_{j,s+1}$ nearest to $\tilde u$ and $\tilde u'$ have norm at most $\kappa'$, and they show~\eqref{eq:sum} for $s+1$.

For $l>s_n$ we have $\beta_l\le2^{-l-6}/\kappa'$. So $\vartheta_s\le2^{-s_n}$ for all $s>s_n$. Let $a_N$ be as in Lemma~\ref{lem:an}(a), and let $b_N$ be the corresponding points for $b$. For $N>n$ we have $\anc_n(a_N)\subseteq\Anc_n(a)$ and $\anc_n(b_N)\subseteq\Anc_n(b)$. By~\eqref{eq:sum} there are $u_N\in A_{a_N,s_N}$ and $u'_N\in A_{b_N,s_N}$ with norms at most $\kappa'$ and $\|x-u_N-u'_N\|\le2^{-s_n}$. Weak limits of a common subsequence belong to $\HH_a$ and $\HH_b$ by Lemma~\ref{lem:an}(b). So $\dist(x,\HH_a+\HH_b)\le2^{-s_n}\|x\|$ for all $x\in E_{s_n}$ and all large $n$. Since the spaces $E_{s_n}$ increase, $\HH_a+\HH_b$ is dense in $\HH$.
\end{proof}

\section{There are no other invariant subspaces}\label{sec:excl}

\begin{lemma}\label{lem:limits}
Let $n_1<n_2<\cdots$, let $J_k\subseteq I_{s_{n_k}}$, and let $P^{(k)}$ be the orthogonal projection of $\HH$ onto $\sum_{i\in J_k}A_{i,s_{n_k}+1}$. Then there is $y\in X$ such that a subsequence of $(P^{(k)})$ converges to $\Phi(y)$ in the weak operator topology.
\end{lemma}

\begin{proof}
If $J_k=\emptyset$ for infinitely many $k$, take $y=o$. If $J_k\in\cT_{n_k}$ for infinitely many $k$, then for these $k$ we have $\|x-P^{(k)}x\|\le\beta_{s_{n_k}}\|x\|$ for $x\in E_{s_{n_k}}$ by Lemma~\ref{lem:graph}(a). So $P^{(k)}\to1=\Phi(\omega)$ strongly along these $k$. Otherwise $J_k=\{u_k\}$ with $u_k\in V_{n_k}\setminus\{o,\omega\}$ for all large $k$. Passing to a subsequence we may assume that $u_k$ converges to some $y\in X$. Now $P^{(k)}=p_{u_k,s_{n_k}+1}$ and $\Phi_{n_k}(u_k)=p_{u_k,s_{n_k}}$. Let $x,x'\in\bigcup_sE_s$. By~\eqref{eq:old} and Lemma~\ref{lem:Phi}(a) we have for large $k$
\[
|\ip{P^{(k)}x}{x'}-\ip{\Phi(u_k)x}{x'}|\le(\beta_{s_{n_k}}+2^{-n_k-1})\|x\|\|x'\| ,
\]
and $\ip{\Phi(u_k)x}{x'}\to\ip{\Phi(y)x}{x'}$ by Lemma~\ref{lem:Phi}(b).
\end{proof}

\begin{proposition}\label{prop:pair}
Let $v,w\in\HH$. If $\ip{q(T)v}w=0$ for all polynomials $q$, then there is $a\in Z$ with $v\in\HH_a$ and $w\perp\HH_a$.
\end{proposition}

For the operators in \cite{YR26} the corresponding statement is \cite[Lemma~5.9]{YR26}.

\begin{proof}
Suppose that there is no such $a$. The cases $a=o$ and $a=\omega$ show that $v\ne0$ and $w\ne0$. First we show that there are $\varepsilon\in(0,1]$ and $n_0$ such that for all $n\ge n_0$ and all $J\subseteq I_s$, where $s=s_n+1$,
\begin{equation}\label{eq:pair}
\dist(v,E_s[J])\ge\varepsilon\quad\text{or}\quad\|P_{E_s[J]}w\|\ge\varepsilon .
\end{equation}
Note that $I_{s_n+1}=I_{s_n}$. If~\eqref{eq:pair} is false, there are $n_1<n_2<\cdots$ and $J_k\subseteq I_{s_{n_k}}$ such that the projections $P^{(k)}$ in Lemma~\ref{lem:limits} satisfy $P^{(k)}v\to v$ and $P^{(k)}w\to0$. So there is $y\in X$ with $\Phi(y)v=v$ and $\Phi(y)w=0$. If $y\in Z$, then $a=y$ contradicts our assumption. Let $y\in X\setminus Z$. By~\eqref{eq:mixture} $\Phi(y)$ is a convex combination of projections $\Phi(u)=P_{\HH_u}$, $u\in Z$, in which at least two distinct $u$ and $u'$ have positive coefficients. Since $\ip{\Phi(y)v}v=\|v\|^2$ and $\ip{\Phi(y)w}w=0$, we get $v\in\HH_u\cap\HH_{u'}$ and $w\perp\HH_u+\HH_{u'}$. If one of the points $u,u'$ is $o$, then $v=0$; if one of them is $\omega$, then $w=0$; and otherwise $v=0$ by Proposition~\ref{prop:Ha}(b). This is a contradiction.

Let $r=\varepsilon/4$. For vectors $x,y$ let $\|(x,y)\|^2=\|x\|^2+\|y\|^2$. Choose $n\ge n_0$ so large that for $s=s_n+1$ we have $\tau_s\le r$ and $\max(\|(v,w)\|^2,\|v\|+2r,\|w\|+2r)\le1/\tau_s$, and that there are $v^\circ,w^\circ\in E_s$ with $\|v^\circ-v\|,\|w^\circ-w\|<r/4$. The step from $s$ to $s+1$ is a test step. Put $\varpi=\varpi_s$ and $c'=\varpi/r^2$. The following three steps are those in \cite[Section~7]{Tom26c}, which go back to \cite{A5} and \cite{LG26}.

\emph{Step 1. For all $x,y\in E_{s+1}$ there is $U\in\mathcal W_{s+1}$ with}
\[
\varpi\le\operatorname{Re}\ip{Ux}y+c'\,\|(x-v^\circ,y-w^\circ)\|^2.
\]
If $\|(x-v^\circ,y-w^\circ)\|\ge r$, take $U=0$. Otherwise $\|x\|,\|y\|\le1/\tau_s$. Let $f=\Lambda_{s,-}x$ and $f'=\Lambda_{s,+}y$. Since $\Lambda_{s,\pm}$ is the identity on $E_s$ and has norm at most $\sqrt2$, $\|f-v\|\le\sqrt2r+r/4<2r$ and $\|f'-w\|<2r$; so $\|f\|,\|f'\|\le1/\tau_s$. Let $J\subseteq I_s$. If $\dist(f,E_s[J])<\tau_s$, then $\dist(v,E_s[J])<3r<\varepsilon$, so $\|P_{E_s[J]}w\|\ge\varepsilon=4r$ by~\eqref{eq:pair}, and $\|P_{E_s[J]}f'\|\ge2r\ge\tau_s$. So $(f,f')$ belongs to the set $\mathcal D(\tau_s)$ in the test step, and Lemma~\ref{lem:test} applies.

\emph{Step 2. For all $m>s$ and $x,y\in E_m$ there is $U\in\mathcal W_m$ with}
\begin{equation}\label{eq:prop}
\varpi\le\operatorname{Re}\ip{Ux}y+c'\,\|(x-v^\circ,y-w^\circ)\|^2+(e_{s+1}-e_m)\,\|(x,y)\|^2,
\end{equation}
\emph{and for $m>s+1$ this $U$ can be chosen such that $\|\hat U-q(T)\|\le2\tau_m$ for some polynomial $q$.} For $m=s+1$ this is Step~1. Suppose it holds for $m$, and let $x,y\in E_{m+1}$. Apply it to $(\Lambda_{m,-}x,\Lambda_{m,-}y)$ and to $(\Lambda_{m,+}x,\Lambda_{m,+}y)$, and let $U_-,U_+\in\mathcal W_m$ be the operators obtained. Take the mean of the two inequalities. By~\eqref{eq:average} the first terms give $\operatorname{Re}\ip{\Delta_m(U_-,U_+)x}y$. By~\eqref{eq:energy} the mean of $\|(\Lambda_{m,\pm}x,\Lambda_{m,\pm}y)\|^2$ is at most $\|(x,y)\|^2$, and since $\Lambda_{m,\pm}v^\circ=v^\circ$ and $\Lambda_{m,\pm}w^\circ=w^\circ$, the mean of $\|(\Lambda_{m,\pm}x-v^\circ,\Lambda_{m,\pm}y-w^\circ)\|^2$ is at most $\|(x-v^\circ,y-w^\circ)\|^2$. Let $U=q(S_{m+1})$ with $q$ from~\eqref{eq:split} for $U_-,U_+$. Replacing $\Delta_m(U_-,U_+)$ by $U$ changes the first term by at most $(e_m-e_{m+1})\|x\|\|y\|\le(e_m-e_{m+1})\|(x,y)\|^2$. This gives~\eqref{eq:prop} for $m+1$, and the last claim follows from Lemma~\ref{lem:cert}.

\emph{Step 3: conclusion.} Let $x_m,y_m\in E_m$ with $x_m\to v$, $y_m\to w$, and let $U_m\in\mathcal W_m$ and $q_m$ be as in Step~2 for $(x_m,y_m)$, $m>s+1$. We have $\ip{q_m(T)v}w=0$. As $\|\hat U_m\|\le1$ and $\hat U_m|_{E_m}=U_m$,
\[
|\ip{U_mx_m}{y_m}|\le\|x_m-v\|\|y_m\|+\|v\|\|y_m-w\|+2\tau_m\|v\|\|w\|\longrightarrow0 .
\]
Passing to the limit in~\eqref{eq:prop} and using $e_m>0$ and $e_{s+1}\le\varpi\tau_s/4$ we get
\[
\varpi\le c'\,\|(v-v^\circ,w-w^\circ)\|^2+e_{s+1}\,\|(v,w)\|^2\le\frac\varpi{r^2}\cdot\frac{2r^2}{16}+\frac{\varpi\tau_s}4\cdot\frac1{\tau_s}<\varpi ,
\]
a contradiction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{The lattice.} By Lemma~\ref{lem:an}(c) $\HH_a\in\Lat T$ for all $a\in Z$. Let $\mathcal N\in\Lat T$. If $\mathcal N=0$ or $\mathcal N=\HH$, then $\mathcal N=\HH_o$ or $\mathcal N=\HH_\omega$. Otherwise let $v\in\mathcal N$ and $w\in\mathcal N^\perp$ be different from $0$. Then $\ip{q(T)v}w=0$ for all polynomials $q$. By Proposition~\ref{prop:pair} there is $a\in Z$ with $v\in\HH_a$ and $w\perp\HH_a$. Since $v,w\ne0$, we have $a\ne o,\omega$. By Proposition~\ref{prop:Ha}(b) $v$ belongs to only one of the spaces $\HH_b$, $b\in Z\setminus\{o,\omega\}$. So $a$ depends only on $v$. Let $v'\in\mathcal N\setminus\{0\}$ be another vector and $a'$ the corresponding point. Then $w$ is orthogonal to $\HH_a$ and to $\HH_{a'}$, and $a=a'$, because otherwise $\HH_a+\HH_{a'}$ is dense in $\HH$ and $w=0$. Hence $a$ is the same for all $v\in\mathcal N\setminus\{0\}$ and all $w\in\mathcal N^\perp\setminus\{0\}$. This means that $\mathcal N\subseteq\HH_a$ and $\mathcal N^\perp\subseteq\HH_a^\perp$. So $\mathcal N=\HH_a$, and $\Lat T=\{\HH_a:a\in Z\}$.

\emph{The topology.} By Proposition~\ref{prop:Ha} $\HH_a\ne\HH_b$ if $a\ne b$. On the set of the orthogonal projections the weak and the strong operator topology agree. So $a\mapsto\HH_a$ is a continuous bijective map from $Z$ onto $\Lat T$ by Lemma~\ref{lem:Phi}(b). Let $a,a_1,a_2,\ldots\in Z$ be such that $P_{\HH_{a_k}}\to P_{\HH_a}$ strongly. If $(a_k)$ does not converge to $a$, then a subsequence converges to some $y\in X$ with $y\ne a$, and $\Phi(y)=\Phi(a)$. Since $a\mapsto\HH_a$ is injective, $y\notin Z$. So $\Phi(y)$ is a projection and, by~\eqref{eq:mixture}, a convex combination of projections in which $P_{\HH_u}$ and $P_{\HH_{u'}}$ with $u\ne u'$ have positive coefficients. Projections are extreme points of the set of all operators $A$ with $0\le A\le1$. Hence $\HH_u=\HH_{u'}$, a contradiction. So $a\mapsto\HH_a$ is a homeomorphism. The remaining statements about the spaces $\HH_a$ are contained in Proposition~\ref{prop:Ha}. Since $\HH$ is separable and infinite-dimensional, we may identify it with $\ell^2$.

\emph{The spectrum.} We repeat the proof of $\sigma(T)=\Sigma$ in \cite[Section~8]{Tom26c}. Let $\lambda\in\Sigma$. If the step from $s$ to $s+1$ is a normal step, there are $\zeta_s\in\Xi_s$ with $|\zeta_s-\lambda|\le\tau_s$ and a unit vector $g_s\in R_s$ with $M_sg_s=\zeta_sg_s$, and
\[
\|(T-\lambda)g_s\|\le\|(T-\tilde S_{s+1})g_s\|+\|(S_{s+1}-\tilde\Gamma_s(S_s))g_s\|+|\zeta_s-\lambda|\le\gamma_{s+1}+\tfrac12\gamma_s+\tau_s .
\]
So $T-\lambda$ is not bounded below. For $\zeta\notin\Sigma$ and $\tau_s\le\dist(\zeta,\Sigma)$ the operator $\tilde S_s-\zeta$ is, on each $E_m$ and up to a permutation of the summands, an orthogonal sum of copies of $S_s-\zeta$ and of the $M_l-\zeta$, $s\le l<m$. So it is invertible, and the norm of its inverse is at most $\max(\tau_s^{-1},\|(S_s-\zeta)^{-1}\|)$. By~\eqref{eq:vs} and~\eqref{eq:T} $T-\zeta$ is invertible.
\end{proof}

\section{Remarks and questions}\label{sec:rem}

\begin{remark}\label{rem:hull}
Let $T$ be the operator constructed above, and let $\mathcal Q$ be the closure of $\Lat T$ in the weak operator topology. Since $X$ is compact and $Z$ is dense in $X$, Lemma~\ref{lem:Phi}(b) gives $\mathcal Q=\{\Phi(y):y\in X\}$, and by~\eqref{eq:mixture} every element of $\mathcal Q\setminus\Lat T$ is a convex combination of finitely many elements of $\Lat T$ in which at least two coefficients are positive. Projections are extreme points of the set of all operators $A$ with $0\le A\le1$, and by Milman's theorem all extreme points of the closed convex hull of $\Lat T$ belong to $\mathcal Q$. So $\Lat T$ is the set of the extreme points of its closed convex hull in the weak operator topology.
\end{remark}

\begin{remark}
The topology of $\Lat T$ does not determine the order. For instance, $[0,1]$ is homeomorphic to $\Lat T$ for the Volterra operator $T$, whose invariant subspaces form a chain, and by Theorem~\ref{thm:main} also for an operator $T$ for which any two distinct nontrivial invariant subspaces have intersection $0$. Conversely, the order does not determine the topology. Up to isomorphism the ordered set $\Lat T$ in Theorem~\ref{thm:main} depends only on the cardinality of $Z$, and all uncountable Polish spaces have the cardinality of the continuum. So let $L$ consist of a least element, of a greatest element and of continuum many pairwise incomparable elements between them. For every uncountable Polish space $Z$ there is an operator $T$ on $\ell^2$ such that $\Lat T$ is order isomorphic to $L$ and homeomorphic to $Z$.
\end{remark}

\begin{remark}
The condition on the spectrum in Theorem~\ref{thm:main} is almost necessary. Let $T$ be an operator with the other properties in Theorem~\ref{thm:main}, and suppose that $Z$ does not have exactly four points. Then the polynomially convex hull of $\sigma(T)$ is connected. Otherwise, by Runge's theorem, there is an idempotent operator $P\ne0,1$ that is a norm limit of polynomials in $T$. Its range and its kernel are spaces $\HH_a$ and $\HH_b$ with $a\ne b$ in $Z\setminus\{o,\omega\}$. By assumption there is another point $c$ in $Z\setminus\{o,\omega\}$. Then $P\HH_c\subseteq\HH_c\cap\HH_a=0$. So $\HH_c\subseteq\HH_b$, and $\HH_c=\HH_c\cap\HH_b=0$, a contradiction. If $Z$ has at most three points, then $\sigma(T)$ itself is connected, since the range and the kernel of a nontrivial Riesz projection are two distinct elements of $\Lat T\setminus\{0,\ell^2\}$. For four points the statement is false: if $T_1$ is a quasinilpotent operator without nontrivial closed invariant subspaces, then $\Lat(T_1\oplus(1+T_1))$ consists of $0$, $\ell^2\oplus0$, $0\oplus\ell^2$ and $\ell^2\oplus\ell^2$.
\end{remark}

\begin{question}
Let $L$ be a complete lattice with at least two elements and with a Polish topology such that the order is closed and all monotone sequences converge to their suprema or infima. Under which conditions is there an order isomorphism of $L$ onto $\Lat T$, for some operator $T$ on $\ell^2$, that is also a homeomorphism? The condition on monotone sequences is necessary, and it is satisfied if $L$ is compact; in this case the question is \cite[Question~12.2]{Tom26c}.
\end{question}

\begin{question}
For compact zero-dimensional spaces $Y$ with at least three points Yuan and Ren \cite[Theorem~8]{YR26} obtain, in the situation of Corollary~\ref{cor:Y}(b), an operator $T$ such that the algebra of all operators that leave all elements of $\Lat T$ invariant is commutative. Is this possible for every Polish space $Y$ with at least three points? For fewer points this algebra is never commutative, see \cite[Section~2]{YR26}.
\end{question}

\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full
responsibility for its content.

\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
% \MRhref is called by the amsart/book/proc definition of \MR.
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}